\documentclass[12pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[letterpaper,textwidth=5.8in,textheight=8.55in,centering,headheight=16pt,headsep=17pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,70,102}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true,pdfauthor={},pdftitle={Transverse exponential points through codimension three}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\T}{{\mathbb G_m}}
\newcommand{\G}{\mathcal G}
\newcommand{\E}{\mathcal E}

\newcommand{\ii}{\mathrm i}
\newcommand{\per}{2\pi\ii}

\newcommand{\dd}{\mathrm d}
\newcommand{\dlog}{\dd\log}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\et}{\'etale}
\newcommand{\sm}{\mathrm{sm}}
\title[Transverse exponential points]{Transverse exponential points through codimension three}
\date{}
\subjclass[2020]{Primary 11J81, 03C64. Secondary 30C15, 14H05, 32A10}
\keywords{Exponential-algebraic closedness, rotund varieties, transverse intersection, exponential polynomials, Pfaffian counting, algebraic curves}
\begin{document}
\begin{abstract}
For a free irreducible complex variety of codimension at most three in the product of an additive group and its torus, rotundity is equivalent to the existence of a smooth transverse point on the graph of exponentiation. In the affirmative case there are infinitely many such points. We prove density over a hypersurface that moves under the directions of the generic torus fibre. The proof uses two scales at infinity, a connected family of logarithmic charts, and a finite difference argument to avoid branch values at integral periods. Over an additive curve we give an asymptotic count with a sharp square-root exponent for algebraic exceptions. In the cylindrical case we prove density after projection and derive sufficient conditions for density before projection from pole orders and the edge directions of a Newton polygon.
\end{abstract}
\maketitle

\section{Introduction}

Consider polynomial equations in $z_1,\ldots,z_n$ and $e^{z_1},\ldots,e^{z_n}$. Treating the exponential terms as separate variables gives an algebraic variety in
\[
 \G_n=\C^n\times\T^n,\qquad \T^n=(\C^\times)^n.
\]
The original problem is to meet the analytic graph
$\E_n=\{(z,\exp z):z\in\C^n\}$. Even when the numbers of variables and equations agree, one can hide an overdetermined system by taking integral linear combinations of the variables and the corresponding monomials in the exponentials. Zilber's exponential-algebraic closedness conjecture asks whether the dimension obstructions from these operations suffice under a freeness assumption \cite{Zilber,Kirby,AKM}.

All algebraic varieties in the paper are over $\C$. We take a subvariety to be closed unless an open restriction is specified. Dimension of an image means dimension of its Zariski closure. Density without qualification means Zariski density. An integral row $a$ acts by $az=\sum a_jz_j$ and $w^a=\prod w_j^{a_j}$. A matrix acts by its rows. We use the ordinary complex exponential with period $\per$.

\begin{definition}
An irreducible $V\subset\G_n$ is \emph{free} if for every nonzero integral row $a$ both $az$ and $w^a$ are nonconstant on $V$. These two requirements separately are additive and multiplicative freedom. It is \emph{rotund} if for each rank-$k$ integral matrix $M$ with $k$ rows the map
\[
 [M](z,w)=(Mz,w^M)
\]
has image of dimension at least $k$ on $V$. We call a point in $V\cap\E_n$ \emph{transverse} if it belongs to $V_{\sm}$ and the map
\begin{equation}\label{tangent}
  \Theta_{z,w}: T_{(z,w)}V\longrightarrow \C^n,\qquad
  (\dot z,\dot w)\longmapsto\dot z-(\dot w_j/w_j)_j
\end{equation}
is onto.
\end{definition}

The kernel in the ambient tangent space is exactly the tangent to $\E_n$. Equivalently, with local choices of logarithms the equations $z-\log w\in\per\Z^n$ have independent differentials on $V$. These definitions are invariant under simultaneous unimodular coordinate changes. In testing rotundity it suffices to use coordinate projections after such changes, by saturation of the row lattice and finiteness of the resulting isogeny.

\begin{theorem}\label{main}
Let $n\ge1$ and let $V\subset\G_n$ be free and irreducible, of codimension at most three. The following are equivalent.
\begin{enumerate}
\item $V$ is rotund.
\item $V$ has a transverse exponential point.
\item $V$ has infinitely many transverse exponential points.
\end{enumerate}
In particular, for $n\le3$ every free rotund irreducible $V\subset\G_n$ has infinitely many transverse exponential points.
\end{theorem}

The necessity holds without a bound on codimension. Indeed $M\Theta_{z,w}$ factors through the differential of $[M]|_V$, so this differential has rank at least $k$ at a transverse point. A nonvanishing minor on the smooth locus also has generic rank at least $k$. This gives the required dimension inequality. For the last assertion of the theorem use $\dim V\ge n$, obtained from $M=I_n$.

The sufficiency assertion has a relative version. Write
\[
 X=\overline{\operatorname{pr}_z V},\quad
 d=\dim X,\quad r=n-(\dim V-d),\quad
 \operatorname{codim}_{\G_n} V=(n-d)+r .
\]
Thus $r$ is the codimension of the generic fibre in the torus. Put
\begin{equation}\label{chars}
 L=\{m\in\Z^n:w^m\text{ is algebraic over }\C(X)\text{ on }V\},
 \qquad S=\bigcap_{m\in L}\ker(m:\C^n\to\C).
\end{equation}
The subspace $S$ records the torus directions in which a geometric generic fibre can move. More precisely, the smallest coset of a subtorus containing a chosen geometric generic component has direction $S$ in logarithmic coordinates. To see this, first observe that $L$ is saturated. A character constant on a geometric generic component is algebraic over the base field, by embedding the function field in that of the component. Conversely an algebraic character on an irreducible geometric component takes a single value there.

\begin{theorem}[Three density criteria]\label{dense}
Let $V\subset\G_n$ be free and irreducible of dimension at least $n$. Its transverse exponential points are dense in each of the following situations.
\begin{enumerate}
\item $r\le1$.
\item $d=n$.
\item $d=n-1$ and $X+S\ne X$.
\end{enumerate}
\end{theorem}

Here and below $X+S=X$ means invariance under all translations by $S$. In the third case the generic fibre can have any positive dimension. The character values that are algebraic over $X$ may vary along $X$. Even if these values satisfy no equations other than their defining algebraic ones, their logarithms can move the points where a branch value has to be avoided by much more than a period.

\begin{theorem}[The cylindrical alternative]\label{cylinder}
In Theorem~\ref{main} assume rotundity and suppose none of the three criteria of Theorem~\ref{dense} holds. In suitable unimodular coordinates one has
\[
 z=(x,y),\quad w=(u,v),\qquad
 x\in\C^2,\quad y\in\C^s,\qquad s=n-2\ge1,
\]
and
\[
 X=X_0\times\C^s,\qquad V=Z\times\T^s_v.
\]
Here $X_0$ is a free additive curve, $Z$ is a variety in $(x,u,y)$ of dimension $s+1$, and its projection closure $B$ in $(x,u)$ has dimension two or three. The transverse exponential points project densely to $Z$. They are dense in $V$ if $\dim B=3$ or if no nonzero integral linear form in $y$ is algebraic over $\C(B)$ on $Z$.
\end{theorem}

For $\dim B=3$, the claim about density follows from the full product in the base only with an additional argument, given in Section~\ref{sec:cyl}. It uses the fact that the graph in the base then has a variable parameter. For $\dim B=2$ the base exponential points can be isolated. One has to control the new exponentials after specializing at such points. Theorems~\ref{realpole} and \ref{edge} below give further density criteria for this case.

\subsection{Previous results and scope}
Zilber's formulation arises in the theory of pseudo-exponentiation \cite{Zilber}. For the connection with quasiminimality see Bays and Kirby \cite{BK}, and for stronger genericity requirements see \cite{KZ,SEAC}. We impose no Schanuel hypothesis. A transverse intersection can occur at a point of small transcendence degree. We do not require a generic point over a specified field.

Brownawell and Masser \cite{BM} proved density for dominant additive projection. Aslanyan, Kirby and Mantova \cite{AKM} developed a geometric method involving logarithms on algebraic branches at infinity, also for abelian varieties. We include the elementary torus argument with a rank check. Gallinaro \cite{Gall} proved exponential-algebraic closedness for products of a linear space and a torus subvariety using tropical geometry. Our third criterion allows a nonlinear hypersurface and dependence between the factors.

Chandler \cite{Chandler} reports infinitely many solutions for free rotund varieties in three variables. That work also credits the relative hypersurface and exponential sum results of ZiconMiyonowiki. We make no priority claim for the three-variable existence statement or for density on relative hypersurfaces. We give an independent argument, in which the bound three is on the \emph{codimension} for arbitrary $n$. The rank conclusion and the distinction between projected and full density will be important.

For the counting part we use the differential theorem of Ax \cite{Ax}, the block estimates of Binyamini, Novikov and Zak \cite{BNZ}, and Pila's uniform integral point bound \cite{Pila}. Yao \cite{Yao} studies common zeros for polynomial phases using restricted Pfaffian sets and Ax's theorem. We use related methods with meromorphic functions on an arbitrary projective curve and allow new algebraic coordinates before further exponentiation. The relevant local exponent can be much smaller than the largest pole order of an individual coordinate.

\subsection{Outline}
First we count intersections over a curve and bound the contribution of any proper algebraic exclusion. The same bound works with auxiliary coordinates of polynomial growth. Next we slice the generic torus fibre over a hypersurface to a curve. A degeneration of that curve accounts for logarithmic terms which cannot be treated as bounded errors. If the leading normal is rational, we instead invert one torus coordinate and use finite differences at integral periods to keep the inverse unramified. This proves Theorems~\ref{dense} and \ref{main}. The final sections study density in cylinders, where the lifted coordinates can grow exponentially in a period index.

\section{Differentials and exponential independence}\label{sec:ax}

We record the analytic form of the transcendence estimate we need. All transcendence degrees are over $\C$. We use differentials of finitely generated fields over $\C$, distinguished from derivatives of functions on analytic discs. The distinction is particularly useful when identities hold only along a branch.

\begin{lemma}[Ax {\cite{Ax}}]\label{ax}
Let $f_1,\ldots,f_m$ be holomorphic germs on a complex polydisc, with no nonzero integral linear combination constant. If their Jacobian has generic rank $b$, then
\[
 \trdeg_{\C}\C(f_1,\ldots,f_m,e^{f_1},\ldots,e^{f_m})\ge m+b .
\]
\end{lemma}

\begin{proof}
We recall the closed differential argument for this form of the theorem. Write $K$ for the field displayed above and $D$ for the field of meromorphic germs. The space $\Omega^1_{K/\C}$ has dimension $\trdeg K$ over $K$. The forms
\[
 \omega_j=\dlog(e^{f_j})-\dd f_j
\]
are closed and annihilate every coordinate derivation $K\to D$. The joint evaluation map over $D$ has rank at least $b$. It suffices to prove linear independence of the $\omega_j$ over $K$.

If there is a dependence, express one form as a combination of an independent sublist with coefficients $a_j\in K$. Exterior differentiation gives $\sum\dd a_j\wedge\omega_j=0$. Contract with each of the coordinate derivations. The evaluations on the $\omega_j$ are zero, so independence after extension of scalars gives $\partial a_j=0$ for every such derivation. Hence all $a_j$ are complex constants, also covering an empty sublist.

Take a smooth projective model of $K$. At a prime divisor the residue of an exact rational differential is zero, while that of $\dd g/g$ is the order of $g$. These identities follow at the general point by expanding in a transverse parameter. A nontrivial constant dependence therefore puts the integral order vectors of the $e^{f_j}$ in a proper subspace. They have an integral annihilator $a\ne0$ by rational linear algebra. The product $\prod(e^{f_j})^{a_j}$ has zero divisor and is constant by projectivity and normality. Differentiating the germ gives $af$ constant, a contradiction.
\end{proof}

\begin{lemma}\label{indep}
On a smooth compact connected algebraic curve let $g_1,\ldots,g_m$ be rational functions with pairwise nonconstant differences. Their exponentials are independent over the curve field as germs at an ordinary point.
\end{lemma}
\begin{proof}
In a relation of minimal length divide by one term and differentiate to kill the resulting constant. The derivative of each other term is an exponential of a difference times a meromorphic coefficient, using a nonzero rational derivation. Minimality makes each differentiated term zero separately. Hence each corresponding exponential of a difference is meromorphic on the compact curve. This is impossible at a pole, where it has an essential singularity. The same argument applies to finitely many algebraic functions of one variable on a common finite cover.
\end{proof}

We will also use a consequence for extra additive variables. Let $D$ be a smooth algebraic variety and suppose $g_1,\ldots,g_m$ are regular functions with pairwise nonconstant differences. At a general point the differentials of these differences are all nonzero. Slice through that point by affine linear equations so as to retain a tangent direction on which none vanishes. The component of the resulting curve through the point is smooth there and the differences remain nonconstant. Lemma~\ref{indep} on the smooth completion gives independence on this curve for any proposed relation with coefficients regular and nonzero at the point. Here and subsequently this local slicing uses an affine open and an embedding in affine space. Prescribed linear forms on the tangent space extend to linear forms on the ambient space.

\section{Counting above an additive curve}\label{sec:count}

Let $X\subset\C^k$ be an irreducible additively free curve with smooth compact model $C$, and let $B\subset X\times\T^k$ be an irreducible multiplicatively free variety of dimension $k$ dominating $X$. Use coordinates $(x,u)$. On an affine smooth open of $X$ the equation of $B$ is
\begin{equation}\label{eqP}
 P(u)=\sum_{m\in A} p_m u^m=0,\qquad p_m\in\C(C)^\times ,
\end{equation}
where $P$ is irreducible over $\C(C)$ in the Laurent ring. Indeed the prime ideal on the generic fibre has height one in a factorial ring. Clearing denominators and shrinking identifies the equations over the open. The support $A\subset\Z^k$ has at least two elements.

Choose a place of $C$ with a rational uniformizer $1/t$. All counts below take place on this one local sheet for large $|t|$. Let $D$ be the maximum of the pole orders of $(m-m')x$ for $m,m'\in A$, counting regular functions as of order zero. Fix a place with $D>0$, which exists by additive freedom. Fix $m_0\in A$, let $a_m$ be the coefficient of $t^D$ in $(m-m_0)x$, and put
\begin{equation}\label{indicator}
 H(\zeta)=\max_{m\in A}\Re(a_m\zeta^D),\qquad h(\theta)=H(e^{\ii\theta}).
\end{equation}

\begin{theorem}\label{curve}
Fix $0<c<1$ and a proper closed subset $Y\subset B$. In $cR<|t|\le R$ the number of distinct transverse points $(x,e^x)\in B\setminus Y$ is
\begin{equation}\label{asym}
 \frac{D(1-c^D)}{2\pi}\left(\int_0^{2\pi}h(\theta)\,\dd\theta\right)
 R^D+o(R^D).
\end{equation}
The leading constant is positive. Points on $Y$ or failing transversality contribute at most
\begin{equation}\label{error}
 O\big(R^{D/2}(1+\log R)^b\big)
\end{equation}
even with their multiplicities as zeros of $P(e^x)$, for some $b$. More precisely, the scaled counting measures of the good points with weight $R^{-D}$ converge on $\C^\times$ to $\Delta H/(2\pi)$, under $t\mapsto t/R$.
\end{theorem}

\begin{example}\label{sharp}
Take $x_1=t$, $x_2=t^2/(\per)$ and $P=u_1+u_2-2$. The additive coordinates are free, and the two torus coordinates on the line have distinct zeros on its compactification, so are multiplicatively free. Here $D=2$. For every $t=\per j$, $j\in\Z$, the exponential coordinates are $(1,1)$. This fixed proper exclusion removes order $R$ points from the annulus. Thus a general improvement of the exponent $D/2$ in \eqref{error} is impossible.
\end{example}

We will prove the estimate for exclusions in the following slightly stronger setting. This will make the cylinder problem amenable to counting when the new additive coordinates can be kept under polynomial control.

\begin{prop}[Counting lifted exclusions]\label{liftcount}
Let $Z\subset B\times\C^l$ be irreducible of dimension $k$ and dominant over $B$. Write $y$ for the extra coordinates and suppose $(x,y)$ is additively free on $Z$. Work over a nonempty open of $B$ where $Z\to B$ is finite \et. For fixed $M>0$ and a proper closed subset $Y\subset Z\times\T^l$, the number of tuples
\[
 (x,u,y,v)\in Y,\quad u=e^x,\quad v=e^y,\quad
 cR<|t|\le R,\quad \|y\|\le R^M
\]
over this open satisfies \eqref{error}. One may count each tuple with its base multiplicity. The assertion includes $l=0$, $Z=B$. If every plane image under two independent rows in $A-A$ is a line, the bound improves to $O((1+\log R)^b)$.
\end{prop}

\subsection{Multiplicity and the main term}
For $q\in\R^k$ write
\[
 F_q(t)=P(\exp(x(t)-\per q)).
\]
None is identically zero by Lemma~\ref{indep}. Moreover all zero orders sufficiently near the pole are at most $|A|-1$, uniformly in $q$. In fact the Wronskian of the functions $p_m e^{mx}$ is nonzero as a germ. To verify this, choose a basis of their complex span with strictly increasing Taylor orders at an ordinary point. Its Wronskian has a nonzero leading term by the Vandermonde determinant in these orders. On removing the exponential from each column of the original Wronskian, the resulting determinant is meromorphic through the pole, since it uses only derivatives of meromorphic functions. Thus the Wronskian has no zeros on a sufficiently small punctured neighborhood. Any zero of order at least $|A|$ of a nonzero linear combination would contradict invertibility there.

For the main term divide $F_0$ by $\exp(m_0x)$ and denote the quotient by $F$. Group terms according to the entire principal part of $(m-m_0)x$. This writes $F$ as a sum of exponentials of distinct polynomials with zero constant term, having coefficients meromorphic at infinity. Every grouped coefficient is nonzero as a germ by Lemma~\ref{indep}. This grouping handles terms whose leading coefficients in \eqref{indicator} coincide. For background on the zero distribution of exponential polynomials see \cite{HITW}.

On compact subsets of $\C^\times$ one has
\[
 U_R(\zeta)=R^{-D}\log|F(R\zeta)|\le H(\zeta)+o(1).
\]
Off a finite union of rays there is pointwise convergence to $H$. Indeed, for every pair of distinct principal parts avoid the directions on which the leading term of their difference is purely imaginary. In each remaining direction, the largest real part dominates all the others by a positive power of $R$, which absorbs every meromorphic factor.

Here convergence also holds in local $L^1$. Cover a compact annulus by discs of small radius $\rho$ with centers off the exceptional rays and uniformly bounded overlap. A small perturbation of a square mesh suffices. All discs lie in a slightly larger compact annulus. At each center apply the subharmonic mean inequality to $U_R$, which is subharmonic there for sufficiently large $R$. The average of $H-U_R$ on the disc is at most the oscillation of $H$ plus $o(1)$. The uniform upper bound gives the same estimate for $|H-U_R|$, with an additional $o(1)$. Sum after multiplying by the disc areas, let $R$ grow for a fixed covering, then let $\rho$ decrease to zero.

Distributional Laplacians give vague convergence of the scaled zero measures with multiplicity to $\Delta H/(2\pi)$, by the local logarithmic formula for the zero measure \cite{Ransford}. Positivity upgrades convergence on smooth tests to convergence on compactly supported continuous tests by uniform approximation and a cutoff. To compute the radial marginal, apply the Laplacian to a radial test function and integrate by parts twice using $H(re^{\ii\theta})=r^Dh(\theta)$. The result is
\[
 \frac{D^2}{2\pi}\left(\int h\right)r^{D-1}\dd r.
\]
In particular boundary circles have zero mass. Integrating gives \eqref{asym} before exclusions. The integral is positive because $a_{m_0}=0$ and some $a_m\ne0$.

\subsection{The exceptional differential equation}
In the coordinate $t$ put
\[
 P^\dagger=\sum_{m\in A}(p_m'+p_m\,m x')u^m.
\]
Differentiation here defines a derivation on the curve field. The derivative $F_0'$ equals $P^\dagger(e^x)$. We claim $P^\dagger$ does not vanish generically on $B$. Otherwise $P$ divides $P^\dagger$ in the Laurent ring. The quotient must be scalar in the curve field, allowing zero. Indeed the Newton polytope of a nonzero product is the Minkowski sum of the two polytopes, by exposing vertices with generic linear forms. Containment of the numerator polytope in that of $P$ forces every vector of the quotient polytope to be zero. Comparing two distinct coefficients now gives
\[
 \frac{\dd}{\dd t}\left(\frac{p_m}{p_{m'}}e^{(m-m')x}\right)=0,
\]
contradicting additive freedom and the essential singularity at some pole of $(m-m')x$.

At a simple zero the graph over $X$ meets the divisor \eqref{eqP} transversely inside $X\times\T^k$. The graph in $\G_k$ is already transverse to $X\times\T^k$ there by the free torus tangent directions. More explicitly, on the latter space the kernel of \eqref{tangent} is one dimensional and the differential of $P$ is nonzero on it. Hence the point is smooth on $B$ and satisfies \eqref{tangent} on $B$. We may add the closure of $P^\dagger=0$ on the ordinary open to the excluded set. This is a proper exclusion by the claim. Proposition~\ref{liftcount} with $l=0$ will therefore finish Theorem~\ref{curve}, including its measure assertion by exhausting compact sets with finitely many scaled annuli.

\section{From periods to algebraic arcs}\label{sec:arcs}

There are two different restrictions in the counting argument. We count periods only where the corresponding solution is on a proper algebraic subset. We also restrict the \emph{new} variables to polynomial growth. The pole orders in the old variables can be large, and we will keep them out of the power of $R$ in the answer.

\subsection{A constraint along an arc}
Allow the period coordinates $q\in\R^k$ and $r'\in\R^l$ to vary continuously, writing
\begin{equation}\label{logrel}
 f=x-\per q,\qquad g=y-\per r',\qquad
 (x,e^f,y,e^g)\in Y .
\end{equation}
Consider a real analytic path satisfying \eqref{logrel}, with nonconstant $x$, for which all period coordinates are algebraic functions of one real parameter $s$. Complexify the germs at an interior regular point.

\begin{lemma}\label{arclemma}
On this path there are two independent rows $a,b\in A-A$ such that both $af$ and $bf$ are constant.
\end{lemma}
\begin{proof}
The field generated by the period coordinates has transcendence degree at most one. Since $\dim Y\le k+l-1$,
\[
 \trdeg\C(f,g,e^f,e^g)\le k+l.
\]
By Lemma~\ref{ax} some nonzero integral combination $af+bg$ is constant, also trivially true if all the functions are constant.

We first show that a relation can be found using $f$ alone. Suppose otherwise. Lemma~\ref{ax} applied to $f$ gives
\[
 k+1\le\trdeg\C(f,e^f)
 \le\trdeg\C(x,e^f,y,q,r')\le k+1.
\]
Here $(x,e^f,y)$ lies in $Z$, of dimension $k$. Equality forces this tuple to be generic in $Z$ over $\C$, meaning that its germ has dense image, and makes $s$ transcendental over its coordinate field, since the period coordinates are algebraic over $\C(s)$. But
\[
 ax+by=\text{constant}+\per(aq+br')
\]
belongs to that coordinate field and is algebraic over $\C(s)$. A nonconstant such element would make $s$ algebraic over the field. Thus $ax+by$ is constant, contradicting additive freedom on $Z$.

Let $a_0f$ be constant with $a_0\ne0$. Then $a_0x$ is algebraic over $\C(s)$ and nonconstant since $x$ varies on a free curve. The curve field is finite over the field of $a_0x$, so all $x_j$, and hence all $f_j$, are algebraic over $\C(s)$. Partition the terms in $P(e^f)$ by the equivalence
\[
 m\sim m'\quad\Longleftrightarrow\quad (m-m')f\text{ is constant}.
\]
After division within each class by one representative exponential, the sum of coefficients in each class is zero by Lemma~\ref{indep} on a common algebraic cover. Each such equality is an identity of rational functions on $C$, since $x$ varies.

The differences within classes span a nonzero space, as a singleton term cannot vanish. If their span were a line, take a primitive integral generator $a$ of its lattice. Then $af$ is constant. The identities just proved make $P$ vanish identically over $\C(C)$ on $u^a=\exp(af)$. This coset is irreducible by primitivity, as one sees after a unimodular change. Irreducibility of $P$ forces the generic divisor to be this coset, contradicting multiplicative freedom. This proves the lemma, including the assertion that such arcs cannot occur if the requisite pair does not exist.
\end{proof}

\subsection{The counting input}
We use the block form of the restricted sub-Pfaffian counting theorem. We specify the version because a bound just for the complement of all semialgebraic arcs would leave precisely the case of Lemma~\ref{arclemma} untreated. In the terminology of \cite[Theorem 2, Sections 2 and 3]{BNZ}, a basic block is a connected regular definable manifold contained in a connected regular semialgebraic manifold of the same dimension. In particular it is relatively open there by invariance of domain. We use the following consequences of that theorem and the effective cell decomposition of \cite{BV}.
\begin{enumerate}
\item For a restricted sub-Pfaffian set of bounded format and degree, all integer points with coordinates bounded by $H_0\ge2$ are covered by at most $(1+\log H_0)^{O(1)}$ basic blocks contained in the set. For each block its containing semialgebraic manifold has bounded format and degree at most $(1+\log H_0)^{O(1)}$ in the semialgebraic filtration.
\item A relation of bounded format and degree with finite fibres splits over cells into boundedly many continuous selections of bounded format and degree. Sets specified by fixed first-order formulas from these data and a containing manifold as above have at most $(1+\log H_0)^{O(1)}$ connected components.
\end{enumerate}
The first assertion uses degree one for the algebraic numbers being counted. The second follows by decomposing with the parameter variables first, since a band in a fibre would contradict finiteness. For the complexity of fixed formulas and connected components use \cite[formula (12), Proposition 5]{BNZ}, taking the empty Pfaffian chain for the semialgebraic filtration. These are refinements of the counting method of Pila and Wilkie \cite{PW}. We do not need any complexity bound on the relatively open part which is the block itself.

\begin{proof}[Proof of Proposition~\ref{liftcount}]
Use \eqref{logrel} on the annulus in the proposition and require
\[
 |\Im f_i|\le\pi,\qquad |\Im g_j|\le\pi,\qquad \|y\|\le R^M .
\]
Each actual point is obtained from integral periods, with at most two choices per coordinate. Take $H_0$ to be a sufficiently large integral power of $\lceil R\rceil$, so that the period coordinates and the components of $x,y$ are bounded by $H_0$. Such a power exists by the pole expansions of $x$.

The relation including the two real coordinates of $t$ is restricted sub-Pfaffian of bounded format and degree, independently of $R$. Indeed a rational uniformizer on the curve selects a semialgebraic chart by restricting to a small neighborhood of injectivity, and all algebraic conditions have fixed complexity. The real exponential is used only on a bounded interval for each $R$. Rescaling it to a fixed box gives a Pfaffian chain of order one with differential polynomial of degree one, irrespective of the coefficient of the argument. Sine and cosine on $[-\pi,\pi]$ are rational functions of a shifted half-angle tangent on finitely many subintervals, using shifts that avoid its poles on slightly larger intervals. The tangent has polynomial derivative in itself. These functions and the rescalings can be used by introducing graph variables and projecting. If bounded boxes are needed for the image coordinates as well, take bounds exponential in $H_0$ and rescale the image coordinates separately. This changes coefficients only. The height bound for integer points is applied in the \emph{original period variables}.

For fixed periods there are finitely many $t$ by the nonvanishing of $F_q$ as a germ and compactness of the closed annulus within an ordinary sheet. For each $t$ the chosen finite cover gives finitely many $y$. Separate the finitely many possible multiplicities of $F_q$ at $t$ using its derivatives, still of bounded complexity by the differentiation rule for exponentials of meromorphic functions. Apply the second counting input and fix a continuous selection over a cell $D_0$ of periods. The selection is locally the restriction of a real analytic branch. For multiplicity $a$, the derivative of order $a-1$ of $F_q$ has a simple zero in $t$, so this follows for $t$ by the implicit function theorem and continuity. The \et\ map gives the assertion for the remaining coordinates along the branch, using local analytic coordinates on the smooth base open, which we can require for this argument.

For precision about shrinking, if the original open contains singular points of $B$, their contribution is bounded by the case $l=0$ of this proof applied to the singular locus and then by the degree bound on the finite cover. In the case $l=0$ only the analytic choice of $t$ is required. Thus we prove that case first with no smoothness restriction, then use the same argument on the smooth base for $l>0$.

Cover the integer points in $D_0$ by the blocks of the first input. Fix a block $U$ and its containing semialgebraic manifold $S_0$. On the interior of $D_0$ relative to $S_0$ consider, separately for each of the following functions, the subset where the function is locally constant relative to $S_0$,
\[
 t,\qquad (af,bf)\quad
 (a,b\in A-A\text{ independent}).
\]
Here the relative interior means the interior of $D_0\cap S_0$ in $S_0$. It contains $U$. The local constancy sets are given by fixed formulas involving the selection and $S_0$. There are only $(1+\log H_0)^{O(1)}$ connected components in total, and the corresponding function is constant on each such component.

Their union is dense in $U$. Otherwise take a nonempty relatively open patch missed by them. For a zero-dimensional block local constancy is automatic. In positive dimension pass to a smaller patch with Nash coordinates, using semialgebraic stratification \cite{BCR}. The selected functions are analytic in these coordinates. If none of the listed functions is locally constant on any smaller patch, there is a point at which each has a nonzero differential in at least one real component, by analytic uniqueness. A short line segment through this point in a direction avoiding all the kernels gives a path with algebraic period coordinates and nonconstant $t$, on which none of the pairs is constant. This contradicts Lemma~\ref{arclemma}. Since there are finitely many components for fixed $R$, continuity extends the corresponding constant values to their closures inside the domain of the selection. The resulting pieces cover $U$.

A fixed $t$ contributes at most a bounded number of actual points by the finite cover. On a piece with a fixed pair, integral periods give
\begin{equation}\label{plane}
 (ax,bx)=(c_1,c_2)+\per(aq,bq)
\end{equation}
for fixed complex $c_1,c_2$. The image of the curve in this plane has irreducible curve closure, and the fibres are bounded by the degree of the nonconstant function $ax$ on $C$. If the image is a line, two distinct integer pairs in \eqref{plane} would supply an integral direction. Its integral annihilator would give a nonzero integral combination of $x$ constant on $X$, which is impossible.

Otherwise write $e\ge2$ for the degree of the plane curve. Both coordinates on the left of \eqref{plane} have size $O(R^D)$, because the rows belong to $A-A$. After translation and division by $\per$, the integer pairs therefore lie in a real square of side $O(R^D)$, possibly far from the origin. If the transformed curve is distinct from its conjugate, B\'ezout gives at most $e^2$ real points. Otherwise it is defined over $\R$ and Pila's estimate \cite{Pila} gives
\[
 O_e\big(R^{D/e}(1+\log R)^{2e+3}\big)
\]
uniformly in the translate, allowing dependence on the fixed size constant of the square. Only finitely many degrees occur. Summing over all pieces, using the finite fibre bounds and the Wronskian multiplicity bound, proves the proposition. This also completes Theorem~\ref{curve}.
\end{proof}

\begin{remark}
The proof actually gives the power $D/e_0$ if $e_0$ is the least degree greater than one among the plane images in \eqref{plane}. It is enough to use pairs which can occur as within-class differences in partitions of $A$ without singleton classes. For a line $X$ no nonlinear image occurs. This explains the different behavior of linear phases, consistent with the polylogarithmic bound of \cite{Yao} for coprime exponential polynomials with linear phases.
\end{remark}

\section{Slicing and local algebraic branches}\label{sec:slice}

\subsection{Reduction to the curve theorem}
Suppose first $r=1$ in Theorem~\ref{dense}. In an arbitrary nonempty open of $V$ choose a smooth point where the projection to $X$ has rank $d$ and lands in the smooth locus. Require there also that every function appearing in the two freedom conditions have nonzero differential. Each condition holds on a dense open since the functions are nonconstant and the characteristic is zero. There are only countably many rows, so Baire's theorem on a coordinate neighborhood gives such a point. By the same argument choose a tangent vector at it on which all those differentials are nonzero and whose additive projection is nonzero.

Take $d-1$ affine linear cuts through the additive image with common kernel on $T_xX$ the line of this projected vector. Their pullbacks cut $V$ smoothly at the chosen point. The component through the point has dimension $n$, is free by the tangent vector, and projects onto a curve after closure. Indeed the cuts on $X$ are transverse there and the projected vector is nonzero. Theorem~\ref{curve} on this component gives a point in the originally prescribed open, where we also require smoothness on $V$. Surjectivity of \eqref{tangent} already on the section suffices.

For $r=0$ the variety is the full product $X\times\T^n$. In every nonempty open one can first impose a principal open condition, expressed as a Laurent polynomial in the torus coordinates with regular coefficients on an affine open of $X$. Restrict to a curve through a smooth point of $X$ retaining the nonvanishing of its nonzero coefficients and the nonconstant differences of the exponent forms, as after Lemma~\ref{indep}. The exponential substitution cannot vanish identically. The torus directions give transversality. This proves the first criterion.

\subsection{Root extraction with parameters}
Here is the local preparation used for the other two criteria. We give the details to distinguish algebraic ramification from the logarithmic changes of variables later. A polydisc about a purely imaginary vector will always be a complex polydisc. Its imaginary slice is a uniqueness set for holomorphic functions by one-variable uniqueness applied successively.

\begin{lemma}\label{roots}
Let $t$ be a scale parameter and $p$ range over an open set in a complex affine space. Consider a finite collection of algebraic functions on a common finite cover of $(t,p)$, including any specified finite list of exceptional denominators. Near a generic purely imaginary $p$ in a prescribed open box, after a substitution $t\mapsto t^h$ with $h$ a positive integer, the cover over a punctured disc times a polydisc splits into holomorphic sheets. Each nonzero function on a sheet can be written $t^a U(t,p)$ with $a\in\Z$ and $U$ holomorphic and nonvanishing at $t=0$, after recentering and shrinking. The same holds when the parameter space is a point.
\end{lemma}

\begin{proof}
Pass to a finite normal cover of a suitable affine open, using the finite field extensions in question. In characteristic zero it is finite \et\ away from a proper algebraic exceptional locus. Avoid the leading nonzero coefficients in $t$ of the exceptional polynomials and of the denominators of monic equations for the functions and their inverses. This is possible by polynomial uniqueness on the imaginary slice. On the punctured product the only monodromy generator is a loop in $t$. A common power kills its finite permutation action, giving the analytic sheets. This is the local covering argument behind Puiseux expansions \cite{Wall}.

A root of $Z^m+\sum_{i<m}a_i Z^i$ has modulus at most $1+\max_i|a_i|$. Thus both each nonzero function and its reciprocal are bounded by some power of $|t|^{-1}$, up to a fixed factor on smaller polydiscs. The Laurent expansion in $t$ has just finitely many negative terms, with holomorphic parameter coefficients by the Cauchy formula. After extracting the first nonzero term and avoiding its zero set on the imaginary slice one gets the asserted unit. Finitely many sheets and functions require only finitely many such choices.
\end{proof}

In particular suppose a polynomial in an additional unknown $b$, after division by a power of $t$, is holomorphic at $t=0$ with a limiting polynomial nonconstant in $b$. At a generic parameter every finite limiting root is approached by roots on sheets as above. Apply the argument principle on a small circle isolating that root. The nearby bounded roots extend holomorphically across $t=0$ after the power substitution by removability. This reasoning permits multiple limiting roots. We can lift the sheets to any fixed finite cover by the same procedure, enlarging the power again as necessary. When a rational map to a base is being used we require its generic image to meet the good open. Denominators on intermediate sheets can equally be handled by taking norms down finite extensions.

\subsection{Dominant additive projection}
If $d=n$, first take a section of $V$ of dimension $n$ generically finite over $\C^n$ through a point in a prescribed smooth open. This uses affine cuts with independent differentials on the kernel of the projection at a point of rank $n$. Shrinking the base we have a finite \et\ cover in that open. Indeed a dominant generically finite morphism is finite \et\ after restricting to suitable opens in characteristic zero, and the image of the complement of the good open in the section has smaller dimension.

Set $z=R\xi$, $R=t^{-h}$ with $h$ sufficiently divisible. Lemma~\ref{roots} near a generic imaginary center gives
\[
 \log w=A\log t+U(t,\xi)
\]
on a sheet, with $A\in\Z^n$ and $U$ holomorphic up to $t=0$, taking logarithms of units. Use positive $t$ from now on in such formulas. Round $R\xi_{\rm center}/(\per)$ to an integral vector $j$. The equation
\[
 z=\per j+A\log t+U(t,z/R)
\]
is a contraction on a closed ball of sufficiently large fixed radius about $\per j+A\log t$. Indeed $z/R$ remains in the smaller polydisc, the holomorphic term is bounded and its derivative in $z$ is $O(1/R)$. At the solution the linearization of the equation after subtraction is invertible, precisely the rank requirement on the section. This proves the second criterion of Theorem~\ref{dense}.

\section{A hypersurface moved by the fibre}\label{sec:moving}

Assume the third criterion of Theorem~\ref{dense}. Fix a nonempty open of $V_{\sm}$ in which the solution must lie. We work inside it from the outset. The main task is to arrange one last complex equation on a curve while preserving all the prescribed open conditions.

\subsection{A curve inside the generic fibre}
Choose coordinates using the saturated lattice $L$ in \eqref{chars}. Write
\[
 z=(x,y),\quad w=(u,v),\quad
 x\in\C^k,\quad y\in\C^s,\quad k+s=n,
\]
where the $u$ characters are a basis of $L$ and $S$ is the $y$ space. Here $s>0$ and $k=0$ is allowed. The coordinates $u$ are algebraic over $X$ and multiplicatively independent modulo constants. On a geometric generic component no nontrivial monomial in $v$ is constant. These assertions concern two different fields of constants, respectively $\C$ and an algebraic closure of $\C(X)$.

\begin{lemma}\label{cut}
After a finite extension of $\C(X)$ there is a smooth projective geometrically integral curve with rational functions $v_1,\ldots,v_s$ and a finite collection of marked points such that the following properties hold.
\begin{enumerate}
\item Off the marks the curve maps immersively into the chosen open of the generic fibre after extension of scalars, with the indicated coordinate functions.
\item The vectors $c=(\ord v_j)_{1\le j\le s}$ at the marks span $\R^s$ and sum to zero.
\end{enumerate}
Over a smooth open of a finite \et\ cover of $X$ the data spread out to a family with the same properties and disjoint marked sections.
\end{lemma}

\begin{proof}
Work first over an algebraic closure of $\C(X)$. Choose a projective model of a geometric generic component and resolve it, retaining a dense open on which the map to the original component is an isomorphism. We use resolution in characteristic zero \cite{Hir,Wlod}. The order vectors at the finitely many prime divisors supporting the divisors of the $v_j$ must span. Otherwise a nontrivial monomial would have zero divisor on a normal projective variety and be constant.

If the dimension exceeds one, take successive sufficiently general very ample sections. By Bertini's theorem \cite{Hart} the resulting curve is smooth and irreducible, meets every one of these divisors in its smooth locus transversely and avoids their pairwise intersections. For the last two requirements one avoids a fixed finite union of codimension at least two and uses base point free sections on the smooth parts. Positivity of the degree of each divisor under the very ample embedding ensures it is met. The curve meets the good open. For a component of dimension one simply use its smooth projective model. Mark all points outside the good open and all zeros and poles of the functions. The order vectors still span and their sum vanishes by the degree of principal divisors.

All defining equations, maps and individual marked points are defined over a finite extension, since only finitely many elements of the algebraic closure have been used. Spread out over a suitable open in the normalization of the base in this extension. Smoothness, geometric integrality, and the disjoint sections persist on shrinking. One can check the open conditions on the punctured family by excluding the constructible images of their failure loci, which miss the generic point. The vertical components of divisors of the functions can also be removed. The immersion in the fibre together with the \et\ base coordinates gives an injective differential on the total family. This proves the lemma.
\end{proof}

The dimension of this family is $n$. We will prove that \eqref{tangent} is onto already on it. Extra fibre variables in $V$ need no further constraints.

\subsection{Two scales}
Let $P(x,y)$ be an irreducible polynomial defining $X$. Because $X+S\ne X$ its largest $y$-degree $b_*$ is positive. Keep all terms of that degree and among them those of largest $x$-degree, obtaining a bihomogeneous part $P_*$. Some marked order vector $c$ has $\partial_cP_*\ne0$ as a polynomial in the $y$ variables, by Lemma~\ref{cut}. A unimodular change in the $y$ block makes this vector $m e_s$ for $m>0$, with $e_s$ the last coordinate vector. The leading part still has positive degree in $y_s$. Write $y=(y',y_s)$.

For positive integers $M<N$ use
\begin{equation}\label{scaling}
 T=t^{-M},\quad R=t^{-N},\quad
 x=T\xi,\quad y'=R\eta,\quad y_s=R b .
\end{equation}
Choose $N/M$ so large that the leading polynomial for this substitution is exactly $P_*(\xi,\eta,b)$. This follows by comparing the finitely many weights $M\deg_x+N\deg_y$. We may multiply $M,N$ by a common positive integer subsequently. The hierarchy of these scales allows the torus directions in the generic fibre to control the highest degree in the last equation.

The projection forgetting $y_s$ is dominant and generically finite on $X$. At generic imaginary parameters $p=(\xi,\eta)$ the limiting polynomial has a finite root $b_0$. By Lemma~\ref{roots} and the argument following it we may take a holomorphic branch $b=b(t,p)$ with that limit, and lift to the cover in Lemma~\ref{cut}, on which
\begin{equation}\label{uunits}
 \log u=A\log t+U(t,\xi,\eta),\qquad A\in\Z^k.
\end{equation}
Here and below $U$ is holomorphic up to the central divisor. Avoid also the exceptional polynomials for the family, using the generically finite projection to $(x,y')$. Thus $x,y'$ are local coordinates on the base for $t\ne0$. The distinct limiting roots can be kept separate by working at a generic parameter even when their multiplicities are greater than one.

\subsection{Solving the algebraic character equations}
For $l\in\Z^k$ let $\xi_0=\per l/T$. The first $k$ exponential equations are solved by
\begin{equation}\label{Xi}
 \xi=\xi_0+t^M\big(A\log t+U(t,\xi,\eta)\big)
        ,\qquad \xi=\Xi(t,\xi_0,\eta)
\end{equation}
where $\Xi$ denotes the solution. The implicit function theorem gives a holomorphic function of the independent variables $t,t^M\log t,\xi_0,\eta$ near their limiting values. The eliminated derivative is invertible for small $t$. Put
\begin{equation}\label{G}
 G(t,\xi_0,\eta)=R\,b(t,\Xi(t,\xi_0,\eta),\eta).
\end{equation}
When $k=0$ all expressions involving $l,\xi_0,u$ are omitted.

We will use the expansions of these functions on fixed smaller polydiscs, treating $\xi_0$ as a continuous variable before the lattice choice. More generally, if $F=t^{-N}\Phi(t,t^M\log t,p)$ for holomorphic $\Phi$, then
\begin{equation}\label{expansion}
 F=\sum_{j\ge-N} t^j P_j(\log t,p),
\end{equation}
with polynomial $P_j$ in the logarithm and holomorphic coefficients in $p$. There are finitely many terms up to any prescribed power, and the series is absolutely convergent for small positive $t$. Truncating the multivariate Taylor series at sufficiently high total degree gives a uniform error of smaller order than any prescribed retained power, including after fixed parameter differentiations on a smaller box. Thus a first nonzero coefficient, with its highest nonzero log power, determines the asymptotic at a generic parameter. The same applies to sums with multiples of $\log t$. In particular, for some $\epsilon>0$,
\begin{equation}\label{leading}
 R^{-1}G=b_0(\xi_0,\eta)+O(t^\epsilon)
\end{equation}
with the same precision for any fixed number of parameter derivatives. We decrease $\epsilon$ when necessary. A function with an expansion of this kind in which all coefficients vanish identically is identically zero for small $t$ by convergence.

We have left a family of projective curves whose base parameters before \eqref{Xi} are $(t,p)$, $p=(\xi,\eta)$. The remaining equations on a local chart of that family are
\begin{align}
 y'&=\per j'+\log v',\label{first}\\
 0&=\per j_s+\log v_s-G(t,\xi_0,y'/R),\label{last}
\end{align}
where $j=(j',j_s)\in\Z^s$ and $v=(v',v_s)$. In evaluating the chart use $p=(\Xi(t,\xi_0,y'/R),y'/R)$. In particular the variation of $p$ with $y'$ has derivative $O(R^{-1})$. The logarithms refer to local choices, absorbed into $j$ when changed by periods. When $s=1$ the first equation is empty.

\section{Matching a logarithmic displacement}\label{sec:matching}

The family of punctured curves in Section~\ref{sec:moving} need not have a smooth limit at $t=0$. We construct charts that allow both the coefficient of $\log t$ and the bounded real term in one linear combination of logarithms to be prescribed. The first prescription uses connectedness. The second uses the logarithms of meromorphic functions on a component.

\begin{lemma}\label{charts}
Near a generic central parameter $p_0$ one can associate to the family a connected finite graph with rational labels $D_i\in\Q^s$ on its vertices. It has marked rays with the order vectors $c$ of Lemma~\ref{cut}. The following charts are available for small positive $t$.
\begin{enumerate}
\item At an ordinary point of component $i$ there is a local coordinate $q$ along the curve with
\[
 \log v=D_i\log t+L_i(t^{1/m_i},p,q),
\]
where $m_i$ is a positive integer and $L_i$ is holomorphic.
\item At a mark on $i$, in a logarithmic coordinate $\tau$ with $\Re\tau$ sufficiently negative,
\begin{equation}\label{mark}
 \log v=D_i\log t+c\tau+L_i(t,p,e^\tau)
\end{equation}
with the last term holomorphic at the origin in its first and last variables.
\item On an edge $ij$, for $0<\lambda<1$ and a bounded variable $q$, the expansion is
\begin{align}
 \log v={}&((1-\lambda)D_i+\lambda D_j)\log t\notag\\
           &+(D_i-D_j)q+L_{ij}(p)+o(1).\label{edgechart}
\end{align}
The error is locally uniform with derivatives in $p,q$.
\end{enumerate}
At fixed $t\ne0$ the displayed parameters are local coordinates, possibly on analytic covers of the charts.
\end{lemma}

\begin{proof}
We explain how to obtain an algebraic model over the parameter divisor. The substitutions \eqref{scaling} are algebraic before \eqref{Xi}. Normalize a smooth affine parameter base in the finite sheet fields after the power substitution of Lemma~\ref{roots}, choosing a component if the base change splits. Above a general polydisc at $t=0$ these sheets are analytically separate copies of that polydisc. Indeed the sections over the punctured product extend by boundedness of integral generators. Equivalently the normalization there is the union of the normal discs obtained by extending the sheets, by uniqueness of finite normalization. One can also see this by extending the idempotents of the sheets as locally bounded holomorphic functions on the normal space. Thus $t,p$ are analytic coordinates at general points of the chosen divisor and we may work algebraically at its generic point. All further generic choices can be met at an imaginary center because the projection of an exceptional proper closed subset of this divisor under its finite map is proper.

Take a proper model of the smooth projective curve over this base, by closure in projective space, and resolve the total space and the union of the central divisor, the closures of the marks, the zeros and poles of the $v_j$ and the complement of the good open. We use a resolution with simple normal crossings, an isomorphism over the locus already smooth with the required normal crossings \cite{Hir,Wlod}. The punctured good fibres have only disjoint marks. A divisor mapping into a proper subset of the base, unless it dominates the chosen central divisor, can be avoided near its generic point by properness. In fact its closed image has codimension at least one and cannot contain that divisor unless equal to it near the generic point.

The horizontal marks are sections after shrinking about the generic point of $t=0$. This follows from the valuative criterion for the discrete valuation ring there and extension over a neighborhood. A section meets a single vertical component of multiplicity one at a smooth point of the central fibre. Indeed pulling back a local equation for $t$ gives order one, excluding a crossing or a larger multiplicity. Distinct sections do not meet there by normal crossings on the surface over the generic parameters.

By generic smoothness over $p$ for the total space and the strata, the slice at general fixed $p$ is a smooth surface with a simple normal crossings divisor near the central fibre. For this assertion one can remove the critical values on each stratum and shrink about the central fibre, using properness. The central fibre is connected by Stein factorization \cite{Stein}. The finite factor is birational because the generic fibre is geometrically integral, and is an isomorphism because the base is normal. The vertices are the components of the reduced central curve at $p_0$ and the edges are the crossings. The marked sections give the rays. Only charts near this one fibre, varying locally with $p$, are needed.

At the general point of a component let $m_i=\ord_i(t)$ and $D_i=\ord_i(v)/m_i$, using orders coordinatewise. At an ordinary point take coordinates $r,q$ so $t=r^{m_i}$ by taking a local root of the unit in the equation for $t$. Then $v=r^{m_iD_i}$ times a vector of units. This gives the first chart. At a mark use $r=t$ and the coordinate vanishing on the mark, written $e^\tau$, to obtain \eqref{mark}. The order along the horizontal divisor equals the generic marked order. At a crossing use coordinates $r,h$ with
\[
 t=r^{m_i}h^{m_j},\qquad
 v=r^{m_iD_i}h^{m_jD_j}\cdot\text{units}.
\]
Absorb the unit of $t$ into $r$. Put
\[
 r=t^{(1-\lambda)/m_i}e^{q/m_i},\qquad
 h=t^{\lambda/m_j}e^{-q/m_j}.
\]
Both tend to zero, and taking logarithms gives \eqref{edgechart}. These coordinates can be taken with $p$ as the remaining parameters by smoothness on the strata. For positive $t$ the ordinary, crossing and punctured mark charts avoid every excluded divisor on a sufficiently small neighborhood. The logarithmic charts have nonzero derivative in the fibre variable wherever used.
\end{proof}

\begin{prop}[Real matching]\label{match}
Fix a nonzero real row $a$ on $\R^s$ and any $d_0,e_0\in\R$. On a chart one has
\[
 \log v=D_0\log t+L_0(p,q)+o(1),\qquad aD_0=d_0,
\]
with a point $q_0$ satisfying
\[
 \Re(aL_0(p_0,q_0))=e_0,\qquad
 \partial_q(aL_0)(p_0,q_0)\ne0 .
\]
The error tends to zero uniformly on a fixed smaller polydisc along with parameter derivatives.
\end{prop}

\begin{proof}
Give vertex $i$ height $aD_i$, interpolating linearly on edges. Give a marked ray height $a(D_i+\lambda c)$ for $\lambda\ge0$. The order vectors span and sum to zero, so heights tend to both infinities. Follow a finite path between points strictly below and strictly above $d_0$. The level is attained inside a nonconstant edge or ray, or at a vertex incident with a nonconstant edge or ray. A segment of constant height causes no problem by taking an endpoint where the path leaves the level.

In the interior of an edge use \eqref{edgechart}. In the interior of a ray use $\tau=\lambda\log t+q$ in \eqref{mark}. The bounded term in the projected expression is affine in $q$ with nonzero slope. Any fixed real value and nonzero derivative result by choosing the center of $q$.

For the vertex case, on the compact component $i$ the functions
\[
 g_j=\left.(v_j^{m_i}/t^{m_iD_{i,j}})\right|_i
\]
are nonzero meromorphic functions, defined first at the generic point by zero order there. Off crossings and marks the real part of the limiting logarithm projected by $a$ is the single-valued function
\[
 h_i=\frac1{m_i}\sum_j a_j\log|g_j|.
\]
At a crossing with $i'$ the vector of orders of the $g_j$ is $m_im_{i'}(D_{i'}-D_i)$ by the crossing chart. At a mark it is $m_i c$. Thus a nonconstant incident slope gives a genuine logarithmic singularity. The sum of the real logarithmic coefficients is zero by the divisor theorem, so $h_i$ is unbounded in both directions. Its critical points away from the exceptional points are zeros of the nonzero meromorphic differential $\sum a_j\,\dlog g_j$, hence finite in number. A connected smooth complex curve stays connected after deleting finitely many points. On the remaining locus the function takes every real value, and local logarithms give the nonzero derivative required.
\end{proof}

\begin{remark}
This use of the graph needs neither a reduced central fibre nor a global labeling of its components over the parameter base. Normalizing the orders by $m_i$ ensures that the same logarithmic scale is being matched on both sides of every crossing.
\end{remark}

\section{Large real displacements and irrational normals}\label{sec:escape}

Take generic imaginary centers $(\alpha,\beta)$ for $(\xi_0,\eta)$. Choose the lattice point $\xi_0=\per l/T$ by rounding $\alpha$ with error $O(1/T)$. At the center put
\[
 D_R=\Re G(t,\xi_0,\beta),\qquad J_R=\Im G(t,\xi_0,\beta).
\]
Choose $j$ initially by coordinatewise rounding so that
\begin{equation}\label{round}
 \per j-(R\beta,\ii J_R)=\ii\Delta,\qquad \Delta\in\R^s,\qquad
 \|\Delta\|=O(1).
\end{equation}
We allow subsequent adjustment by one of a fixed finite set of integer vectors. All asymptotic statements in this section are for positive $t\to0$.

\subsection{A uniform implicit step}
On \eqref{mark} suppose $\tau$ lies in a disc on which $\Re\tau$ is sufficiently negative and $c'\tau=o(R)$ uniformly, writing $c=(c',c_s)$. Then \eqref{first} has a unique local solution with
\begin{equation}\label{ysolve}
 y'=\per j'+D_i'\log t+c'\tau+O(1).
\end{equation}
Indeed take a fixed radius greater than the supremum norm of the holomorphic remainder, centered at the three displayed terms. The equation maps the closed ball into itself. The parameters stay in the prepared polydisc since $y'/R=\beta+o(1)$ and $\Xi=\alpha+o(1)$. The derivative in $y'$ is $O(1/R)$ by \eqref{Xi}, since only the bounded holomorphic part depends on $p$. Thus this is a contraction. The solution varies holomorphically in $\tau$ by invertibility of the linearized equation and uniqueness, including on a neighborhood of the contour when the inequalities hold with slack. The same argument applies to the charts of Proposition~\ref{match} on fixed compact $q$-discs, with center $\per j'+D_0'\log t$. In all cases a simple zero of the remaining holomorphic equation \eqref{last} gives full rank on the $n$-dimensional family. This follows by successive block elimination using the invertible derivatives in \eqref{Xi} and \eqref{first}.

\subsection{A limiting root off the imaginary slice}
Suppose a leading root $b_0$ has nonzero real part at a generic imaginary center. Since $P_*$ is homogeneous in $(\eta,b)$, replacement of $(\beta,b_0)$ by $(-\beta,-b_0)$ changes the sign of that real part. Take a center and branch giving $D_R<0$ with $|D_R|\asymp R$ by \eqref{leading}. The strict inequality permits the generic choices of the preceding sections.

Use the designated mark $c=m e_s$ at which $c'=0$. Let $\tau$ vary on the disc about $D_R/m$ of radius $\delta |D_R|$ for a fixed $0<\delta<1/(2m)$. Then $y'-R\beta=O(1+|\log t|)$ by \eqref{ysolve}. The derivative in $y'$ of $G(t,\xi_0,y'/R)$ is bounded on the relevant ball by \eqref{leading}. The left side of \eqref{last} therefore becomes
\[
 -D_R+m\tau+O(1+|\log t|).
\]
The error is smaller than the modulus of the affine function on the circle. Rouch\'e's theorem gives exactly one zero counted with multiplicity, hence a simple one. The mark chart is being used arbitrarily close to its missing point, but $e^\tau\ne0$ throughout the disc. All open conditions continue to hold there.

\subsection{Displacement below the main scale}
We may now work on a box where the chosen $b_0$ is purely imaginary on the imaginary slice. The normal row
\begin{equation}\label{normal}
 a=(-D_\eta b_0(\alpha,\beta),1)
\end{equation}
is real, by differentiation along the imaginary slice. Restrict the real part of \eqref{expansion} for $G$ to this slice. If the first nonzero term grows faster than $|\log t|$, choose a generic center where its leading coefficient is nonzero. All preceding real coefficients vanish identically on the box, so they vanish also after rounding $\alpha$ to $\xi_0$. We obtain
\[
 |\log t|=o(|D_R|),\qquad |D_R|=o(R),
\]
and $D_R$ has fixed sign for small $t$. By spanning and the sum-zero property choose a mark with $ac$ of the opposite sign. Use a disc about $D_R/(ac)$ of radius $\delta |D_R|$ small enough that $\Re\tau$ stays negative of order $|D_R|$. Now $y'-R\beta=O(|D_R|)$ and the displacement is $o(R)$. The first derivative of $G$ in $y'$ tends to $D_\eta b_0(\alpha,\beta)$ there and its second derivatives are $O(1/R)$. More explicitly,
\[
 G(t,\xi_0,y'/R)-G(t,\xi_0,\beta)
   = D_\eta b_0(\alpha,\beta)c'\tau+o(|D_R|).
\]
Substitution in \eqref{last} gives $-D_R+(ac)\tau+o(|D_R|)$ uniformly. Rouch\'e again gives a simple root.

\subsection{Logarithmic and bounded displacement}
The remaining possibility, after shrinking the imaginary box, is a uniform expansion
\begin{equation}\label{realexp}
 \Re G(t,\xi_0,\eta)=d_0(\xi_0,\eta)\log t+e_0(\xi_0,\eta)+o(1)
\end{equation}
on that slice with real analytic coefficients. Indeed only finitely many powers and log powers in \eqref{expansion} are larger than a constant in magnitude. If the row \eqref{normal} is irrational as a direction at some center, take such a center satisfying all needed generic conditions. When the row varies on a connected open box, the rational possibilities, normalized by last coordinate one, lie in a countable union of closed sets with empty interior by real analytic uniqueness. If the row is constant and irrational there is no restriction.

Use Proposition~\ref{match} with $d_0=d_0(\alpha,\beta)$ and $e_0=e_0(\alpha,\beta)$ and denote the resulting bounded term by $L_0(p,q)$. On a small closed disc about the supplied $q_0$, solving \eqref{first} gives
\begin{align*}
 y'-R\beta={}&\ii\Delta'+D_0'\log t+
 L_0'((\alpha,\beta),q)+o(1).
\end{align*}
Here a prime on a vector means its first $s-1$ coordinates. Replacing $p$ by the center is valid since the parameter changes by $O(t^M(1+|\log t|)+R^{-1}(1+|\log t|))$. The error in replacing $D_\eta(G/R)$ by $D_\eta b_0(\alpha,\beta)$ at the center is $O(t^\epsilon+1/T)$. Multiplied by the logarithmic displacement this still tends to zero, as does the quadratic error $O((1+|\log t|)^2/R)$. Variation of the real analytic coefficients of \eqref{realexp} under rounding gives another $o(1)$ term. Thus \eqref{last}, after cancellation of the $\log t$ coefficient, has left side
\begin{equation}\label{bounded}
 a\big(L_0((\alpha,\beta),q)+\ii\Delta\big)-e_0(\alpha,\beta)+o(1).
\end{equation}
The real part of the main term at $q_0$ is zero.

The subgroup $a\Z^s$ is dense in $\R$ since it contains $1$ and an irrational number. The holomorphic function
\[
 q\longmapsto a\big(L_0((\alpha,\beta),q)-L_0((\alpha,\beta),q_0)\big)
\]
has a simple zero at $q_0$. Fix a small circle enclosing that zero alone and let $\nu>0$ be its minimum modulus on the circle. The imaginary values needing cancellation at $q_0$ range over a bounded interval by \eqref{round}. A finite net from $2\pi a\Z^s$ therefore allows adjustment of $j$ by a bounded shift to make the constant error smaller than $\nu/3$. The remaining errors in \eqref{bounded} tend to zero uniformly for these finitely many shifts. Rouch\'e gives the required simple zero.

\section{The rational normal and integral periods}\label{sec:phase}

The last case of the moving hypersurface argument has a rational normal at every point of a connected imaginary box. The row is constant by continuity. The leading root $b_0$ is linear in $\eta$ with rational coefficients and no constant term. Indeed its $\eta$-derivative is constant by holomorphic uniqueness, and scaling $\eta$ by a scalar near one scales the root by the same scalar by homogeneity and separation of distinct roots. For $s=1$ the finite leading root is zero directly. Hence the rational hyperplane so obtained divides $P_*$ in the sense that its linear equation is a polynomial factor.

Change coordinates unimodularly in the $y$ block to make this hyperplane $y_s=0$. Repeat the construction of Section~\ref{sec:moving} for the limiting root zero at general parameters in these coordinates. The leading part is still bihomogeneous and depends on the new $y_s$, because it is divisible by $y_s$. At this step no designated mark in the last direction is needed. If the real displacement grows faster than $|\log t|$, the argument below the main scale in Section~\ref{sec:escape} applies with $a=e_s^*$. We can thus assume \eqref{realexp} on the imaginary slice and, on smaller complex polydiscs,
\begin{equation}\label{slow}
 |G|+\|D_\eta G\|\le C R t^\epsilon
\end{equation}
for some $\epsilon>0$, by \eqref{leading} with $b_0=0$.

\subsection{What has to be avoided}
The function $v_s$ is nonconstant on the generic curve by the spanning of the order vectors. Regard it as a finite map to $\mathbb P^1$. Include in a finite list of algebraic functions $B_j$ over $X$ all finite nonzero branch values and images of omitted points, including the zeros and poles of the torus coordinates. For each $v_i$ with $i<s$ take a polynomial equation over the polynomial ring in $v_s$ with coefficients in the base field of the family. Use an equation with nonzero leading and constant coefficients as polynomials in $v_s$, by removing any unnecessary powers. Include all nonzero roots of every nonzero coefficient polynomial in the list. Require the corresponding leading coefficients to be regular and nonzero. All statements about the finite map, good locus and equations hold on an open by spreading out, splitting finite fields of definition as necessary. For instance the branch and mark loci are finite over a smaller base, and one can shrink to keep their specified sections and the degrees of all polynomials.

Apply Lemma~\ref{roots} again, allowing a common further power change and shrinking of the polydisc. All leading coefficients and nonzero values are powers of $t$ times holomorphic units. In particular after substitution of \eqref{Xi},
\[
 \log B_j=b_j\log t+U_j(t,\Xi,\eta),\qquad b_j\in\Z ,
\]
where the $U_j$ are holomorphic. Fix the logarithms and put
\[
 F_j(t,\xi_0,\eta)=G(t,\xi_0,\eta)-\log B_j .
\]
Our goal is to invert $v_s=\exp G$. Its value must avoid all $B_j$ on a whole ball in the $y'$ variables, so that logarithms of the remaining coordinates can subsequently be solved for. An accidental coincidence on a single lattice can survive taking the formal leading term. We use the following obstruction to exact identities.

\begin{lemma}\label{nonpoly}
Fix a sufficiently small $t>0$. If $F_j$ is independent of $\eta$ on the parameter box, it cannot be a polynomial in $\xi_0$. For $k=0$ this excludes independence of $\eta$ altogether.
\end{lemma}
\begin{proof}
A polynomial identity would read, in local coordinates on a finite cover of $X$,
\begin{equation}\label{polyeq}
 y_s-\log B_j=Q(x-\log u)
\end{equation}
for a complex polynomial $Q$. Indeed $x-\log u=T\xi_0$, and the change of variables in \eqref{Xi} is invertible. The image of $x-\log u$ contains an open in $\C^k$. The cover here can be taken to be a single algebraic model for the relevant functions, since the parameters $t,\xi,\eta$ with $t$ fixed are just scaled local coordinates on the base. All functions before taking logarithms in \eqref{polyeq} are rational on that model.

Continue the identity on a smooth projective model along loops avoiding the poles and the zeros of functions being logged. A loop based at the chosen chart and going once about a general point of a prime divisor changes the logarithms by $\per$ times their orders along it. Such loops are obtained by paths in the connected complement and a small transverse circle. Thus, if $d\in\Z^k$ is the vector of orders of $u$ and $b$ the order of $B_j$ there, we have
\[
 Q(W-\per d)-Q(W)=-\per b .
\]
This is an identity on an open and hence a polynomial identity. The $d$ span $\R^k$ by multiplicative freedom and projectivity. The first derivatives of $Q$ have a full set of independent periods and are polynomials, hence constants, since restriction to each period direction is a periodic polynomial. Write $Q(W)=qW+c$. We have $qd=b$ at every divisor, so $q$ is rational by solving on a basis. Clear denominators by an integer $h>0$. The function $B_j^h/u^{hq}$ has zero divisor, hence is constant. Locally $\log B_j-q\log u$ is then constant. This makes $y_s-qx$ constant, contrary to additive freedom. For $k=0$ the same divisor argument makes $B_j$ constant and then $y_s$ constant.
\end{proof}

\begin{prop}[A ball avoiding the branch values]\label{avoid}
For some $\delta>0$ and along a sequence $t\downarrow0$ there are lattice choices
\[
 \xi_0=\per l/T,\qquad y'_0=\per j',\qquad \eta_0=y'_0/R
\]
in the sense that $\xi_0,\eta_0$ lie in the prepared imaginary boxes, with the following property. Throughout
\begin{equation}\label{ball}
 \|y'-y'_0\|\le t^{-\delta},\qquad \eta=y'/R ,
\end{equation}
all $|\exp F_j-1|$ are bounded below by $t^C$ for a common $C$ and small $t$. For each $j$ the ratio of the largest to the smallest value on the ball is bounded independently of $t$. If $s=1$ this is a statement at a point.
\end{prop}

\begin{proof}
Take $0<\delta<\min(\epsilon,N)$ in \eqref{slow}. Variation of each $F_j$ on \eqref{ball} is $o(1)$ by integration along line segments and the holomorphic unit formulas. This already proves the ratio assertion whenever the central value of $\exp F_j$ is bounded away from $1$, including values tending to zero or infinity. Indeed $\exp F_j$ changes by a factor $1+o(1)$.

\smallskip
\noindent\emph{Growing variation.}
Use the series \eqref{expansion} and first suppose that some growing term of $G$ depends nontrivially on $\eta$. A growing term means a negative power of $t$ times a log power, or a strictly positive power of $|\log t|$ at power zero. The only possible growing variation of the real part on the imaginary slice is $d_0(\xi_0,\eta)\log t$ in \eqref{realexp}. If $d_0$ varies with $\eta$, take a smaller box where it stays a positive distance from all the finitely many integers $b_j$. Every $\Re F_j$ then tends uniformly to one of the two infinities and any grid centers there work.

Otherwise the first growing variation in $\eta$ is imaginary on this slice. There is a real coordinate on the imaginary $\eta$ slice and a smaller box on which the derivative of each $\Im F_j$ in that coordinate has constant sign and magnitude comparable to a common $H(t)\to\infty$. To see this, differentiate the first varying coefficient in a direction where it is nonconstant. Shrink about a point where that derivative is nonzero. Terms from $U_j$ have bounded derivatives, and the earlier coefficients are independent of $\eta$ by holomorphic uniqueness. By \eqref{slow}, $H(t)/R\to0$.

Fix the other parameters at grid choices. Along the selected interval there are $O(H(t))$ intervals on which a phase is within $\rho$ of $2\pi\Z$, for any fixed small $\rho>0$. Each has length $O(\rho/H(t))$ by monotonicity and the derivative bound. A grid of spacing $2\pi/R$ therefore has proportion $O(\rho+H(t)/R)$ of its points in this exceptional set. Choose $\rho$ sufficiently small for the entire finite list, then $t$ sufficiently small. At some grid center all phases stay away from $2\pi\Z$, as required.

\smallskip
\noindent\emph{Terms independent of the fast variable.}
We may now assume all growing terms are independent of $\eta$. The variation with $\eta$ is bounded on smaller complex polydiscs by the expansion and holomorphic uniqueness. First consider the $J$ functions $F_j$ entirely independent of $\eta$ as germs in the expansion. If $J>0$ we have $k>0$ by Lemma~\ref{nonpoly}. Choose an integer $d_1$ with $Md_1>N$. For each listed function, some derivative of order $d_1$ with respect to $\xi_0$ is nonzero as a germ. Otherwise all derivatives of that order vanish and the function would be polynomial. Choose a single integral direction $h$ so that $D_h^{d_1}F_j$ is nonzero as a germ for every one of them. For each $j$ choose a nonzero polynomial coefficient of this directional derivative as a polynomial in $h$, evaluating its analytic coefficients at a suitable point if necessary. The product of the finitely many resulting nonzero polynomials cannot vanish on $\Z^k$.

Take a generic imaginary center $\alpha$ at which the first nonzero power and highest log coefficient of each of these derivatives is nonzero. For the functions which depend on $\eta$, require also that their first coefficient varying with $\eta$ still varies there when $\xi_0=\alpha$. These are finitely many open dense conditions on a smaller box. Let $l_0$ round $T\alpha/(\per)$. Among
\[
 l=l_0+qh,\qquad q=0,1,\ldots,d_1J
\]
there is a choice for which
\begin{equation}\label{sep}
 \dist(F_j,\,\per\Z)\ge t^{C_0}
\end{equation}
for all $J$ functions and a fixed sufficiently large $C_0$.

Indeed, otherwise one function is within $t^{C_0}$ of $\per\Z$ at $d_1+1$ distinct indices $q_i$. Choose integer weights $w_i$ annihilating all polynomials of degree less than $d_1$ in these indices but not $q^{d_1}$, by clearing the denominators in the divided difference. There are only finitely many possible index patterns. The weighted sum of values tends to zero since the step is $\per t^M h$ and derivatives are $O(t^{-N})$ by \eqref{G} and the unit formulas. More precisely, write the leading term of $D_h^{d_1}F_j$ at $\alpha$ as $c t^\lambda(\log t)^b$, $c\ne0$. Uniformly on the shrinking segments, the derivative divided by $t^\lambda(\log t)^b$ tends to $c$. Taylor expansion along the direction with integral remainder at order $d_1$ gives the sum as
\[
 \frac{(\per)^{d_1}}{d_1!}\left(\sum_i w_i q_i^{d_1}\right)
       t^{Md_1+\lambda}(\log t)^b(c+o(1)).
\]
Its modulus is much greater than $t^{C_0}$ on choosing $C_0$ larger than the finitely many exponents. But the sum is within $O(t^{C_0})$ of $\per\Z$ and tends to zero. This is a contradiction. Near the zeros of $\exp F-1$ distance to $\per\Z$ is comparable with $|\exp F-1|$, and away from their fixed small neighborhoods the latter is bounded below. This proves the required estimate for the independent list. If that list is empty take any rounded choice at a generic $\alpha$.

\smallskip
\noindent\emph{Bounded variation at a smaller scale.}
With those choices $\xi_0\to\alpha$, fix an imaginary $\eta_*$ in the box. For each remaining function, the expression
\[
 \frac{F_j(t,\xi_0,\eta)-F_j(t,\xi_0,\eta_*)}{\lambda_j(t)},
 \qquad \lambda_j(t)=t^{a_j}|\log t|^{b'_j},
\]
converges locally uniformly to a nonconstant holomorphic function of $\eta$, for a suitable bounded positive scale $\lambda_j$. Use the first coefficient depending on $\eta$ in \eqref{expansion}. All earlier coefficients cancel exactly, including after the rounding of $\xi_0$. Our choice of $\alpha$ preserves nonconstancy. Shrink about $\eta_*$ so that the unnormalized differences have modulus less than one.

Subtract a multiple of $\per$ from each $F_j$ to give its value at $\eta_*$ imaginary part of modulus at most $\pi$. Along a common subsequence its adjusted value there divided by $\lambda_j$ either has a finite limit or tends to infinity in modulus. In the first case avoid the zero set of the nonconstant limiting function after addition of that finite limit. Holomorphic uniqueness allows a fixed smaller complex polydisc centered on the imaginary slice where all these adjusted $|F_j|$ are comparable to $\lambda_j$. In the second case they are comparable to the central modulus at $\eta_*$, which dominates $\lambda_j$. In this argument the imaginary parts remain of modulus at most $\pi+1$ and the real parts vary by less than two. On this strip $|e^F-1|$ is comparable to $|F|$ near zero, to $e^{\Re F}$ for $\Re F\ge1$, and to one for $\Re F\le-1$, with compact intermediate regions away from zero harmless. This proves the lower bound and the ratio assertion on the smaller polydisc. Take the grid point $\eta_0$ in its interior with room for \eqref{ball}, since $t^{-\delta}/R\to0$. All estimates may be made on a neighborhood of the closed ball.
\end{proof}

\subsection{Inverting on the ball}
\begin{proof}[Completion of Theorem~\ref{dense}]
Only the rational normal case remains. Set $E=\exp G$ on the ball in Proposition~\ref{avoid}. There $|E|$ lies between two fixed powers of $t$ by \eqref{realexp} at the center and \eqref{slow} on the ball. Its variation is by a bounded factor. The same power bounds and bounded ratios hold for every $|E-B_j|$, by
\[
 E-B_j=B_j(\exp F_j-1)
\]
and the unit formulas. Factor each nonzero coefficient polynomial in $v_s$ from the preparation at the start of Section~\ref{sec:phase}. After evaluation at $E$ its modulus has the same type of bounds, since roots at zero contribute powers of $E$ and all nonzero roots occur in the list.

The graph of $E$ avoids every branch and excluded value. Pulling the finite map of the projective family back to this graph gives a finite unramified covering. A slightly enlarged ball is simply connected, so we can choose a holomorphic inverse branch of $v_s=E$ there. The branch is in our prescribed good open. The remaining coordinates $v_i$, $i<s$, are nowhere zero on it. Their moduli lie between fixed powers of $t$. Indeed each satisfies a polynomial equation with coefficients bounded as just proved, with nonzero constant and leading coefficients, so apply the root bound also to reciprocals.

In fact each modulus varies by at most a bounded factor. At any root of the polynomial, a term of largest modulus must be matched by another of at least that modulus divided by the number of other terms. Comparing the two powers of $|v_i|$ gives an interval about the appropriate root of a coefficient ratio. Replacing the coefficients by their central moduli enlarges the ratio of endpoints by only a fixed factor. The union of these finitely many intervals contains every root modulus throughout the ball. A continuous branch stays in one connected component of that union, whose endpoint ratio is bounded by the product of the individual bounds.

Choose holomorphic logarithms of $v'$ with bounded imaginary parts at the center. The real parts are $O(1+|\log t|)$ on the ball. The interior derivative estimate for harmonic functions on complex coordinate discs, together with the Cauchy--Riemann equations, gives
\[
 \|D_{y'}\log v'\|=O\big(t^\delta(1+|\log t|)\big)
\]
on the concentric half-ball. It follows that $y'\mapsto y'_0+\log v'(y')$ maps the closed ball of radius $C_1(1+|\log t|)$ about $y'_0$ into itself, for sufficiently large fixed $C_1$ and all sufficiently small $t$ in the sequence. It is a contraction there. At its fixed point the first $s-1$ equations hold. The equation for $v_s$ already holds by construction. If $s=1$, only the unramified inversion is necessary.

The derivative eliminated by \eqref{Xi} is invertible, the inverse of $v_s$ is unramified, and the final fixed point equation has invertible linearization. In the middle step $v_s-\exp G$ and $\log v_s-G$ have proportional nonzero differentials at a solution, after a choice of period. Thus \eqref{tangent} is surjective on the chosen family, and hence on $V$. Together with Sections~\ref{sec:slice} and \ref{sec:escape} this proves all the density criteria.
\end{proof}

\section{The codimension bound and cylinders}\label{sec:cyl}

We return to a free rotund $V$ of codimension at most three. By Theorem~\ref{dense} only the case
\begin{equation}\label{remaining}
 d=n-1,\qquad r=2,\qquad X+S=X
\end{equation}
remains. In particular $n\ge3$. We analyze the dimension constraints before addressing the possible density of the lifts.

\begin{proof}[Proof of Theorem~\ref{cylinder}]
Take unimodular coordinates as in Section~\ref{sec:moving}. Since the $u$ coordinates are algebraic over $X$, the generic torus fibre has dimension $n-2\le s$. Hence $k\le2$. Invariance gives $X=X_0\times\C^s$ with $X_0$ a hypersurface in $\C^k$. We cannot have $k=0$ since $X$ is proper, or $k=1$ since a point would violate additive freedom. Therefore $k=2$ and the base $X_0$ is a free additive curve.

Let $Z$ be the projection closure of $V$ after forgetting $v$. Algebraicity of $u$ over $X$ gives $\dim Z=\dim X=s+1$. The closed irreducible product $Z\times\T^s$ contains $V$ and has its dimension, giving equality. Let $B$ be the closure after also forgetting $y$. Rotundity for the projection onto the two $x$ coordinates and their paired characters gives $\dim B\ge2$, while $B\subset X_0\times\T^2$ gives $\dim B\le3$. Its freedom is inherited from $V$. Transverse exponential points are dense on $B$ by the first criterion of Theorem~\ref{dense}.

In any nonempty open of $Z$ take a smaller open where the map to $B$ is smooth and both varieties are smooth. This uses generic smoothness and dominance. The image contains a nonempty open of $B$. Choose a transverse exponential point there and a lift in the smaller open. Set $v=e^y$. The differential of the projection onto $B$ is surjective, so the first two components of \eqref{tangent} have full rank. Varying $v$ alone accounts for the remaining $s$ components. This gives projected density.

Suppose first that no nonzero integral form in $y$ is algebraic over $\C(B)$. To meet a nonempty principal open of $V$, express its defining function as a Laurent polynomial in $v$ with regular coefficients on $Z$. Shrink the open on $Z$ to keep all nonzero coefficients nonvanishing and all differences of distinct exponent forms in $y$ with nonzero differential along the fibres. The latter holds generically by the assumption and separability, since the kernel of the relative differential in the function field is the relative algebraic closure of the base field. Choose a base point and lift as above. On an algebraic curve in the fibre through the lift choose a tangent direction avoiding the finitely many kernels. This is possible by smoothness and the slicing argument after Lemma~\ref{indep}. The exponential Laurent sum does not vanish identically on the curve, so a nearby lift meets the specified open. A single monomial needs no curve. This proves density in this case.

Now suppose $\dim B=3$, so $B=X_0\times\T^2$. In particular $s\ge2$. Take a smooth open on $Z$ over which the map to the smooth part of $B$ is a submersion. At one lift as above consider the analytic germ $W$ obtained by imposing $u=e^x$ inside $Z$. It is smooth of dimension $s-1$ and submersive onto the germ of the graph over the curve. We show this one germ is already Zariski dense in $Z$. Its image in $B$ is dense by Lemma~\ref{indep}, since an open complex arc of the graph over $X_0$ satisfies no further Laurent equation. For every $x$ in a smaller disc it contains an analytic open piece in a smooth fibre of dimension $s-2$. If its algebraic closure in $Z$ were proper, that closure would dominate $B$ with generic fibre dimension strictly less than $s-2$, by the fibre dimension theorem. The dense image of the disc meets this generic open, a contradiction.

Consequently the germs $(x,y)$ on $W$ have no nontrivial integral constant combination. Their Jacobian on $W$ has rank $s-1$, since $u=e^x$ and $(x,u,y)$ are the coordinates of $Z$. Applying Lemma~\ref{ax} now gives
\[
 \trdeg\C(x,y,e^x,e^y)\ge (s+2)+(s-1)=2s+1=\dim V.
\]
The lifted germ is therefore dense in $V$. All its points sufficiently near the chosen lift are transverse by the submersion calculation. This completes the proof.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{main}]
If \eqref{remaining} does not hold, one of the density criteria applies, since $(n-d)+r\le3$. Otherwise Theorem~\ref{cylinder} gives density after projection onto the positive-dimensional $Z$. Either conclusion gives infinitely many transverse points. The converse and the dimension assertion were proved after the statement.
\end{proof}

\begin{cor}[All translates]\label{translate}
For any free irreducible variety of codimension at most three, rotundity is equivalent to the following property. For every $c\in\T^n$ there are infinitely many smooth transverse intersections with $w=c\exp z$.
\end{cor}
\begin{proof}
Multiply the torus coordinates by $c^{-1}$. This preserves freedom, all the dimensions in the rotundity test, and the logarithmic tangent map.
\end{proof}

\begin{prop}[One extra exponential]\label{scalar}
In the remaining case $\dim B=2$ of Theorem~\ref{cylinder}, either the transverse points are dense or, up to unimodular coordinates in the last block,
\[
 V=(Z_1\times\T)\times(\C^{s-1}\times\T^{s-1})
\]
with $Z_1\subset B\times\C$ an irreducible surface, generically finite over $B$ and additively free in $(x,y_1)$. Density for $V$ in the latter form is equivalent to density for $Z_1\times\T$.
\end{prop}
\begin{proof}
The lattice of integral rows $a$ for which $ay$ is algebraic over $\C(B)$ is saturated and has rank at most one. Indeed the fibre has dimension $s-1$, and two independent algebraic linear coordinates would reduce this to at most $s-2$. In rank zero apply Theorem~\ref{cylinder}. In rank one take a primitive generator as first row. The projection closure onto $(x,u,y_1)$ has dimension two, and equality of dimensions gives $Z=Z_1\times\C^{s-1}$. The extra factor has dense exponential graph by Lemma~\ref{indep} on a general affine line, and the tangent tests are direct sums. Products of dense sets are dense, by taking closures one factor at a time.
\end{proof}

This reduces the outstanding density issue in every ambient dimension in Theorem~\ref{main} to three exponential coordinates. In particular the full density assertion in arbitrary dimension through codimension three is equivalent to its three-variable instance under the same freedom and rotundity hypotheses. In the reduction, the first factor is free and inherits rotundity by composing its matrix tests with the projection.

\section{Controlled lifts at a real direction}\label{sec:real}

We prove a first density criterion which also applies to curves in more than two coordinates. Return to $X,B,P$ and $A$ in Section~\ref{sec:count}. An integral change of coordinates need not make the direction below rational.

\begin{theorem}\label{realpole}
Let $Z\subset B\times\C^l$ be irreducible and dominant over $B$, with $(x,y)$ additively free. On the compact model of $X$ suppose there is a place and a meromorphic local function $\tau$ of pole order $D>0$ such that
\begin{equation}\label{realpolecond}
 x_j=\lambda_j\tau+O(1),\qquad\lambda\in\R^k,\qquad
 \#\{m\lambda:m\in A\}\ge2.
\end{equation}
Then $Z\times\T^l$ has dense transverse exponential points.
\end{theorem}

We first reduce to $\dim Z=k$. To meet a prescribed nonempty open of $Z\times\T^l$, its projection contains a nonempty open of $Z$. Choose a smooth point there where $Z\to B$ is smooth over a smooth point and all the differentials of nonzero integral forms in $(x,y)$ are nonzero, by Baire's theorem. Choose a tangent vector avoiding their kernels with nonzero projection to $B$. Intersect with $\dim Z-k$ affine linear equations through that point annihilating the chosen vector and independent on the vertical tangent. The component through it has dimension $k$, dominates $B$ by the differential test and retains additive freedom. Its product with $\T^l$ meets the original open, and transversality on this section suffices in the original smooth open.

After replacing $\tau$ by $x_j/\lambda_j$ for one $\lambda_j\ne0$ it is rational on the curve and the condition persists. The maximum pole order of the support differences is precisely $D$. The region
\begin{equation}\label{ann}
 R/2\le|\tau|\le3R
\end{equation}
on our local branch is contained in a bounded number of fixed-ratio annuli of uniformizer scale comparable with $R^{1/D}$. Thus the exceptional estimates in Section~\ref{sec:count} are $O(R^{1/2}(1+\log R)^b)$ here, also for lifts subject to a polynomial size bound. The following lower estimate will supply a larger set.

\begin{lemma}\label{denom}
For any Laurent polynomial $Q$ in $u$ over $\C(C)$ nonzero on $B$, there are $\gg R$ distinct base exponential points in \eqref{ann} for which
\[
 \max_j(|u_j|+|u_j|^{-1})\le R^{C_1},
 \qquad |Q(e^x)|\ge R^{-C_1}
\]
for some fixed $C_1$. One can require transversality and any fixed nonempty open on $B$.
\end{lemma}

\begin{proof}
Take a sheet with $t=\tau^{1/D}$ near the positive imaginary $\tau$ ray. For this proof $1/t$ is a local analytic uniformizer. Write $x=\lambda\tau+h(1/t)$ with $h$ holomorphic. Group terms with the same real slope $\nu=m\lambda$ to obtain
\[
 P(e^x)=\sum_\nu C_\nu(t)e^{\nu\tau},\qquad
 C_\nu(t)=t^{m_\nu}c_\nu(1/t),\quad c_\nu(0)\ne0.
\]
Nonvanishing follows from Lemma~\ref{indep} applied to each group before removal of its common exponential. Although $t$ is a local coordinate, that application only involves the original rational functions on $C$. Choose $\sigma\in\R$ where the maximum $H_1=\max_\nu(m_\nu/D+\nu\sigma)$ is attained at least twice. Such a corner exists by the two distinct extreme slopes.

For $L>0$ large let
\[
 \tau=\ii L+\sigma\log L+\zeta,\qquad
 \phi(L)=(e^{\ii\lambda_j L})_{j=1}^k
\]
and let $K$ be the closure of this one-parameter subgroup, allowing all real arguments. The normalized function $L^{-H_1}P(e^x)$ differs by $o(1)$ uniformly on compact $\zeta$-discs from
\begin{equation}\label{limitpoly}
 \sum_{m_\nu/D+\nu\sigma=H_1}
    \ii^{m_\nu/D}c_\nu(0)\,\phi(L)^{a(\nu)}e^{\nu\zeta},
\end{equation}
using the fixed sheet, where $a(\nu)\in A$ has slope $\nu$. Representatives agree as characters on $K$ by continuity. At the identity phase the function in \eqref{limitpoly} has a zero. Otherwise its entire logarithm would have real part bounded above by $C(1+|\zeta|)$. The Borel--Carath\'eodory inequality and Cauchy estimates on growing discs \cite{Ahl} would make that logarithm affine, contradicting linear independence of exponentials with distinct slopes.

Take a small closed disc containing a zero with zero-free boundary. On a relatively open neighborhood $U$ of the identity in $K$ the boundary stays zero-free with a uniform positive lower bound, upon shrinking $U$. For sufficiently large returns to $U$, Rouch\'e gives a fixed positive number $b$ of zeros inside with multiplicity. The returns to any nonempty relatively open subset have bounded gaps. Indeed translates by flow elements cover $K$ by density, and a finite subcover suffices. Consequently one can take $\gg R$ disjoint such discs in the $\tau$ plane for $R\le L\le2R$ by spacing the centers by more than the diameter. They lie in \eqref{ann} and the real parts of $x_j$ are $O(1+\log R)$ on them.

The potential difficulty is that $Q$ could be extremely small at the selected zeros. Normalize $Q(e^x)$ by its own maximal power $L^{H_2}$ as above, and write $\mathcal F,\mathcal Q$ for the two normalized functions. Both are obtained from holomorphic functions of $\zeta$, complex phase variables near the identity, and the small quantities
\[
 L^{-1/D},\qquad L^{-1}\log L,\qquad
 L^{-\delta_1},\ldots,L^{-\delta_m}
\]
where the $\delta_j>0$ are the finitely many positive gaps from the respective maxima. Indeed
\[
 t=L^{1/D}\big(\ii+\sigma L^{-1}\log L+L^{-1}\zeta\big)^{1/D}
\]
uses a holomorphic unit after the displayed power is removed. In extending the phase variables off $K$ fix just one monomial representative for each group. Only the restriction to $K$ is used.

Take the product of the values of $\mathcal Q$ over the $b$ zeros of $\mathcal F$ in the disc, with multiplicity. The product depends holomorphically on the parameters even if zeros coalesce. For $1\le j\le b$ its underlying power sums are
\[
 \frac{1}{\per}\oint
       \mathcal Q^j\,\frac{\partial_\zeta\mathcal F}{\mathcal F}\,\dd\zeta,
\]
and Newton's identities give the product. The contour is zero-free for all small independent parameters and phases in a sufficiently small complex neighborhood.

Substituting the small quantities into the convergent Taylor series gives an expansion
\[
 \sum_{\gamma\ge0} L^{-\gamma}P_\gamma(\log L,\phi).
\]
The exponents lie in a finitely generated additive semigroup with strictly positive generators, so there are finitely many below each bound and each grouping is finite. The coefficients are polynomials in the logarithm with holomorphic phase coefficients. The series is asymptotic uniformly on a smaller phase neighborhood by Taylor truncation, since all small variables decay at least as a fixed negative power of $L$.

If every coefficient vanished identically on the relative neighborhood in $K$, convergence would give an exact zero product at every sufficiently large return. At least one zero per disjoint disc would be on the proper algebraic subset $Q=0$ of $B$, contrary to Theorem~\ref{curve}. Select the least exponent giving a nonzero coefficient there and then its highest log power with nonzero coefficient. Shrink to a nonempty relatively open subset on which the modulus of this coefficient is bounded below. The product on the corresponding returns has a lower bound by a fixed inverse power of $L$. As each factor is bounded above, each has such a lower bound. Undo the normalization. Finally, removing any fixed proper algebraic subset and all failures of transversality costs $o(R)$ points by Theorem~\ref{curve}. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{realpole}]
After the initial slice restrict to a nonempty open where $Z\to B$ is finite \et\ and surjective. Each $y_j$ satisfies a monic equation whose coefficients are ratios of Laurent polynomials over the base curve field. Apply Lemma~\ref{denom} to a common denominator. Numerators are of at most polynomial growth at the selected points, since their curve coefficients are meromorphic and $u,u^{-1}$ have polynomial bounds. The polynomial root bound gives $\|y\|\le R^M$ for a fixed $M$ for every lift. Thus there are $\gg R$ lifts of polynomial growth. They are transverse on setting $v=e^y$, since the first $k$ equations have full rank on the \et\ cover and the $v$ variables are free. Proposition~\ref{liftcount} excludes only $o(R)$ of these points for any given proper closed subset. This proves density.
\end{proof}

\section{The plane base and its pole directions}\label{sec:plane}

We now take $k=2$ in Section~\ref{sec:count} and write $X$ for the plane curve $X_0$ of Theorem~\ref{cylinder}. Let $B$ be the free surface over it. By Proposition~\ref{scalar} we need only consider an irreducible surface $Z$ in $(x,u,y)$ dominant over $B$, with one extra coordinate $y$ and with $(x_1,x_2,y)$ additively free. Put $V=Z\times\T_v$. The following tests depend on the plane base alone, so apply simultaneously to all such algebraic lifts.

At a pole of the additive coordinates write, in a local parameter $1/t$,
\begin{equation}\label{principal}
 x=v_Dt^D+\cdots+v_1t+O(1),\qquad v_D\ne0.
\end{equation}
Here $D$ is the largest pole order of the two coordinates. Let $\Delta$ be the Newton polygon of the generic torus equation $P$ of $B$, possibly a segment. It is determined up to translation. Put $L(a)=a v_D$ for integral rows $a$. Call the direction rational if some nonzero integral row kills $v_D$. In the other case set $\alpha=(v_D)_2/(v_D)_1$. If some $v_j$ for $0<j<D$ is not complex proportional to $v_D$, let $d$ be the largest such index and say there is a second direction. Equivalently $d$ is the pole order of a nonzero complex form killing $v_D$, when this order is positive.

\begin{theorem}\label{edge}
Transverse exponential points are dense in $V$ if at some pole any one of the following conditions holds.
\begin{enumerate}
\item The direction is rational and $L$ is nonconstant on the support of $P$.
\item The direction is irrational with $\alpha$ real.
\item The ratio $\alpha$ is nonreal and some edge of $\Delta$ has image under $L$ with no nonzero perpendicular vector in the lattice $L(\Z^2)$.
\item The ratio $\alpha$ is nonreal and there is a second direction, unless both $d=D/2$ and $L(\Delta)$ is an equilateral triangle.
\end{enumerate}
For a segment in the third condition use its own direction. In the nonreal case with two-dimensional $\Delta$, failure of density requires $\alpha$ imaginary quadratic or $L(\Delta)$ a rectangle. The triangle exception in the fourth condition requires $\alpha$ imaginary quadratic.
\end{theorem}

The image $L(\Delta)$ uses the real linear extension into $\C=\R^2$ with its usual Euclidean metric. A change of uniformizer multiplies $v_D$ by a nonzero complex scalar, preserving the stated geometric conditions. The definition using a form killing $v_D$ shows the independence of $d$ as well.

\begin{cor}\label{allreal}
If $\Delta$ is two dimensional, a single leading direction which is a complex multiple of a real vector suffices for density for all the lifts. For arbitrary $\Delta$, two distinct rational leading directions suffice.
\end{cor}
\begin{proof}
In the first assertion every nonzero linear map $L$ is nonconstant on the support, so the first two tests apply. For the second, a fixed nonzero difference of support vectors cannot annihilate two distinct directions.
\end{proof}

We give the proof of Theorem~\ref{edge} in stages. The obstruction to avoiding an algebraic hypersurface in the new exponential coordinate is that several analytic functions might collectively take integer values at all large integers. We first bound such coincidences for two growth regimes. The resulting estimates use only one complex variable.

\section{Integer values of a function in a sector}\label{sec:integer}

A sector at infinity means $|z|>R_0$, $|\arg z|<\eta$ with positive $\eta$, possibly decreased in the argument. Powers have their usual positive determination on the positive real ray. For comparison with integrality on the whole tail of the integers for definable functions see \cite{BMRW}. We need sparse-set estimates for complex functions without a real-valuedness assumption.

\begin{prop}\label{fast}
Suppose $h$ is holomorphic in a sector at infinity and there has the uniform asymptotic
\[
 h(z)=C z^b\exp(P(z))(1+o(1)),\qquad
 P(z)=\sum_{j=1}^q c_j z^{\alpha_j},
\]
where $C\ne0$, $b\in\R$, $0<\alpha_1<\cdots<\alpha_q=\alpha<1$ and $\Re c_q>0$. For every $\varepsilon>0$,
\[
 \#\{n\in[N,2N]\cap\Z:h(n)\in\Z\}
       \ll_{h,\varepsilon} N^{\alpha+\varepsilon}.
\]
\end{prop}

\begin{proof}
Choose $\alpha<\delta<1$ with $1-\delta<\varepsilon$. Consider an interval $[M,M+M^\delta]$ with large integral $M$. Let
\[
 k=\left\lfloor M^\alpha/\sqrt{\log M}\right\rfloor,\qquad
 l=(m+1)k ,
\]
where $m$ is a fixed integer with $(m+1)(1-\delta)>1$. At $l$ distinct integers satisfying the counting condition evaluate the $l$ functions
\[
 (z-M)^i h(z)^j,\qquad 0\le i<k,\quad 0\le j\le m.
\]
The evaluation determinant is integral. On $|z-M|\le cM$, for a fixed small $c>0$, the supremum of such a function is at most $(cM)^i\exp(C_m M^\alpha)$ for large $M$.

Use the variable $(z-M)/(cM)$. By Cauchy, the Taylor coefficients of each column function are bounded by its supremum. Multilinearity in the columns kills choices with repeated Taylor degrees. At evaluation arguments of modulus at most $r=M^\delta/(cM)$, the absolute determinant is therefore bounded by the product of all the suprema times
\[
 (l!)^2r^{l(l-1)/2}(1-r)^{-l}.
\]
Indeed in summing over distinct degrees, order them and subtract $0,1,\ldots,l-1$ respectively. The remaining nonnegative indices may be summed independently for an upper bound. One factorial allows all orderings and the other bounds the determinant of monomials. Taking logarithms gives the upper bound
\[
 \frac{l(k-1)}2\log M-\frac{l(l-1)}2(1-\delta)\log M
                         +O_m(l^2+lM^\alpha).
\]
It is strictly negative for large $M$ because $M^\alpha=o(k\log M)$. Every such minor vanishes. Hence there is a nonzero linear combination, in the sense of a nonzero coefficient vector, vanishing at all counted points of this interval. This is also true if there are fewer than $l$ points.

We need a zero bound uniform in the coefficients of this combination. On a smaller scale set
\[
 R=A k M^{1-\alpha},\qquad H(u)=h(M+Ru)/h(M),
\]
with $A$ a sufficiently large fixed constant chosen below. Uniformly for $|u|\le1$,
\begin{equation}\label{growth}
 \log|H(u)|=A k\Re(\alpha c_q u)+o(k).
\end{equation}
Indeed $R/M=o(1)$, and the leading quadratic error is $O(M^\alpha(R/M)^2)=o(k)$. Each lower power contributes $o(k)$ to the difference. The algebraic prefactor and relative error have the same property. In this variable the combination becomes
\[
 F(u)=\sum_{j=0}^m p_j(u)H(u)^j,\qquad \deg p_j<k,
\]
with $\max_j\|p_j\|=1$ after normalization, using the unit-disc supremum. Thus $\sup_{|u|\le1}|F(u)|\le\exp(O_{A,m}(k))$.

For the nonzero $p_j$ draw the affine functions on $[0,1/8]$
\[
 k^{-1}\log\|p_j\| +j A\alpha(\Re c_q)u .
\]
There is a subinterval of length $\gamma>0$ depending only on $m$ where the top line exceeds all the others by at least $\gamma A\alpha\Re c_q$. Remove intervals of radius $\gamma$ about all pairwise intersections and choose $\gamma$ sufficiently small relative to their bounded number. This also works if only one line is present. For the maximizing index $j_0$ there is a point $u_0$ of this subinterval at which
\[
 |p_{j_0}(u_0)|\ge e^{-C_\gamma k}\|p_{j_0}\|.
\]
For proof, interpolate at $k$ equally spaced points in the subinterval. Each Lagrange numerator is bounded by $2^{k-1}$ on the unit disc. The denominators have moduli at least
$(\gamma/(k-1))^{k-1}i!(k-1-i)!$ for $0\le i<k$. Summing the bounds on the basis polynomials gives at most $\exp(C_\gamma k)$ by the factorial estimate.

Choose $A$ with $\gamma A\alpha\Re c_q>C_\gamma+2$. By \eqref{growth} the $j_0$ term then dominates the sum of all other moduli at $u_0$ by a factor tending to infinity if there are other terms. The top line is at least zero on this interval because some norm is one. We get $|F(u_0)|\ge\exp(-O(k))$, in particular the combination is not identically zero. Jensen's formula \cite{Ahl} about $u_0$, with outer radius $1/2$, bounds the number of zeros within radius $1/4$ by $O(k)$. This contains the image of the interval because $M^\delta/R\to0$ and $0\le u_0\le1/8$. Cover $[N,2N]$ by $O(N^{1-\delta})$ such intervals to obtain the bound.
\end{proof}

For small lifts the effective scale may oscillate, but only in an error smaller than every power. We give a version covering a linear oscillation as well.

\begin{lemma}\label{slowint}
Let $M$ be a positive integer, $w=z^{-1/M}$, $b=w\log z$. On a positive real tail let $E(z)$ be a nowhere-zero real analytic complex-valued function with $E(z)=o(z^{-C})$ for every $C>0$. For $a\in\Z$ and $U$ holomorphic at zero put
\[
 h(z)=z^{a/M}U(w,b,E(z)).
\]
The third variable may be omitted. Unless $h$ agrees with a rational-coefficient polynomial on a tail, the positive integers $n$ with $h(n)\in\Z$ have density zero.
\end{lemma}
\begin{proof}
Set the last variable to zero and call the result $H$. Each nonzero germ $z^{a/M}U_0(w,b)$ has a leading term $c z^\rho(\log z)^j$ with $c\ne0$ in the sense of asymptotic equivalence. Indeed the least total Taylor degree in $w,b$ gives a power of $w$ times a nonzero polynomial in $\log z$, and the convergent tail is smaller than its highest log term. The class is closed under any fixed number of differentiations after changing the outside power, by $w'=-w/(Mz)$ and $b'=(-b/M+w)/z$.

If $H$ is not a polynomial take an integer $k>\max(a/M,0)+1$. The $k$th derivative is nonzero as a germ and is $o(1)$ on the positive ray by Cauchy on discs of radius proportional to the argument, using the holomorphic extension of $H$ in a sector. The leading term implies $H^{(k)}(t+\theta)/H^{(k)}(t)\to1$ uniformly for $0\le\theta\le L$ for each fixed positive integer $L$. At $k+1$ distinct integers in $[t,t+L]$ the divided difference of order $k$ is asymptotic to $H^{(k)}(t)/k!$. This follows by the formula integrating the $k$th derivative over the simplex of convex combinations, or by Taylor expansion on the bounded interval. Restoring $E$ gives errors smaller than every inverse power, and the distinct nodes have spacing at least one. Thus the divided difference for $h$ is nonzero and tends to zero. For integer values it belongs to $(L!)^{-1}\Z$ by the interpolation formula, since the product of distances from any one node to the others divides $L!$. At most $k$ integer values are possible in such an interval for large $t$. Letting $L$ grow gives density zero.

If $H$ is a polynomial with a coefficient outside $\Q$, let $k$ be the largest index of such a coefficient. Subtract the higher terms and clear their rational denominators, preserving integrality at the counted nodes. An order-$k$ divided difference of this expression for $h$ would tend to a number outside $\Q$ while lying in the same fixed discrete group. This is impossible, also when $k=0$.

Finally let $H\in\Q[z]$. Either $h-H$ vanishes on a tail or it is eventually nonzero. Indeed expand in the last variable. For the first positive power with a nonzero coefficient germ, its coefficient has a power-log leading term by the preceding argument. All higher powers together are negligible relative to that term times the chosen power of $E$, by convergence. If all the coefficients vanish as germs the analytic power series gives equality, since a nonzero two-variable coefficient has the leading term described above. In the nonzero case the bounded denominators of $H(n)$ and the smallness of the difference exclude all sufficiently large integral values of $h$. This proves the lemma.
\end{proof}

\section{A logarithmic obstruction on the surface}\label{sec:obstruct}

Take a unimodular basis of rows $a,b$ and write
\[
 x'=ax,\quad x''=bx,\qquad u'=u^a,\quad u''=u^b.
\]
In this section primes on these letters label coordinates. Assume the map $B\to X\times\T$ given by $(x,u'')$ is dominant, thus generically finite. On an irreducible surface finite over an open of $Z$ we can regard $x,u,y$ and any further algebraic function $\psi$ in its field as meromorphic functions.

\begin{lemma}\label{rationalidentity}
On a varying analytic branch with $u''=\exp x''$ and $x$ nonconstant, suppose $T_0=(x'-\log u')/(\per)$ is nonconstant. With any local logarithms of $u'$ and a nonzero function $\psi$ on the surface, there is no identity
\begin{equation}\label{identity}
 \frac{y-\log\psi}{\per}=Q(T_0),\qquad Q\in\Q[T].
\end{equation}
\end{lemma}
\begin{proof}
The branch is Zariski dense in the surface. The function $e^{x''}$ is transcendental over $\C(X)$ by the essential singularity at a pole of the nonconstant $x''$, since algebraic functions are meromorphic after finite local ramification. Thus $(x,u'')$ already generates a germ field of transcendence degree two. Embed the field $K$ of the surface into the meromorphic germs along the branch. Differentiation $\partial$ with respect to $x''$ preserves $K$, since $K$ is algebraic over $\C(x'',u'')$ and $\partial u''=u''$. Its constant field is $\C$.

In the two-dimensional space of differentials of $K$ over $\C$, the kernel of evaluation on $\partial$ is generated by
\[
 \omega=\dlog u''-\dd x''.
\]
This is a nonzero form by algebraic independence. A closed form in the kernel is a constant multiple of $\omega$. Indeed if $c\omega$ is closed, contraction of $\dd c\wedge\omega=0$ with $\partial$ gives $\partial c=0$. The argument also works in any finite algebraic extension embedded in the germs.

In particular $\log u'$ is transcendental over $K$. Otherwise apply the argument in $K(\log u')$ to $\dlog u'-\dd(\log u')$, where the second term treats the logarithm as the proposed field element. This form would equal $c\omega$ for a constant $c$. Taking residues on a smooth projective model gives $\ord u'=c\,\ord u''$ at every prime divisor. Some order of $u''$ is nonzero, so $c$ is rational. Clearing denominators produces a nontrivial monomial in $u',u''$ with zero divisor, contradicting multiplicative freedom.

If $\deg Q\ge2$, differentiation of \eqref{identity} gives
\[
 Q'(T_0)=
 \frac{\partial y-\partial\psi/\psi}{\partial x'-\partial u'/u'}\in K ,
\]
which contradicts transcendence. If $Q$ has rational slope $q$, including zero, the closed form argument gives
\[
 \dd(y-qx')-\dlog\psi+q\,\dlog u'=c\omega .
\]
Residues imply $c\in\Q$ as before. After clearing denominators the combined logarithmic terms are the logarithmic differential of a function with zero divisor, hence vanish. Thus $y-qx'+c x''$ is constant, contrary to additive freedom.
\end{proof}

\subsection{Passing from open sets to a finite list}
Fix a nonempty principal open of $Z\times\T$ to be met. After removing a power of $v$, its defining function is a polynomial in $v$ with nonzero constant term and leading coefficient over $\C(Z)$. On an irreducible finite cover of an open of $Z$ take a splitting field and list its nonzero roots $\psi_1,\ldots,\psi_b$, possibly an empty list. Shrink to a nonempty open in $X\times\T$ with coordinates $(x,u'')$ over which all maps of this tower are finite \et\ and surjective and the varieties are smooth. This is possible by generic finiteness, normalizing in the function fields and restricting to the loci where the resulting models agree with the original ones. We require that $x''$ is a local parameter, that $y,u',\psi_j$ are regular and nonvanishing, and that the polynomial factorization holds with both extreme coefficients nonzero. We may also require that the fibre in $u'$ consists of all torus roots of the specialized Laurent equation by \eqref{eqP}. These are finitely many generic conditions. In particular $y$ is nonzero as a rational function by additive freedom.

On the branch $u''=\exp x''$, a solution of $T_0=n\in\Z$ with $\dd T_0\ne0$ gives a transverse point on setting $v=e^y$. Indeed $x''-\log u''$ is a submersion in the \et\ coordinates and on its vanishing curve the other logarithmic equation has nonzero derivative. The remaining tangent direction comes from varying $v$. This rank calculation descends through the finite \et\ cover. At such a point the prescribed open condition fails only if
\begin{equation}\label{inttest}
 h_j(n)=\frac{y(n)-\log\psi_j(n)}{\per}\in\Z
\end{equation}
for some $j$. Different logarithms give the same integrality test. We shall make coherent choices on a varying branch so that Lemma~\ref{rationalidentity} applies.

\section{Branches with prescribed integral period}\label{sec:branches}

We now construct solutions of $T_0=n$ for every sufficiently large integer in an appropriate coordinate system. We handle rational and irrational leading directions in the same local calculation. The growth of $y$ along the branch will depend on one rational order.

\subsection{Choosing the two rows}
In case 1 of Theorem~\ref{edge}, choose a primitive row $b$ killing $v_D$ and complete it to a basis $a,b$. In these coordinates $x'$ has pole order $D$ and $x''$ has order $d<D$, with $d=0$ meaning regular. The Laurent equation for $B$ depends on $u'$ after removing monomial factors because $L$ is nonconstant on its support. Consequently the projection to $(x,u'')$ is dominant. If $d>0$, one can choose signs of the two rows and a sheet of $x'\sim \per z$ near the positive real $z$ ray so that the leading term of $x''$ has positive real part on that ray. Indeed the available leading coefficients from the sheets and the sign of $a$ include two differing by a rotation of angle $\pi d/D$ strictly between zero and $\pi$. At least one has nonzero real part and the sign of $b$ can then be chosen. Write $\beta=0$ in this rational case.

For an irrational direction choose an edge of $\Delta$ with primitive integral direction $a$ and complete to $a,b$. Choose the sign of $b$ so that this edge gives the highest power of $u''$ in the transformed Laurent equation. Indeed the second exponent of a support vector $m$ is $\det(a,m)/\det(a,b)$. For a segment either sign works. The coefficient of that highest power contains at least two powers of $u'$, so again the map to $(x,u'')$ is dominant. Put
\[
 \beta=L(b)/L(a).
\]
For nonreal $\alpha$, choose the sign of $a$ so that $\Im\beta<0$. This leaves the highest edge unchanged. For real irrational $\alpha$ the number $\beta$ is real irrational. If there is no second direction, $x_2=\alpha x_1+O(1)$ and Theorem~\ref{realpole} gives density since distinct support terms have distinct slopes. We can therefore assume a second direction in this real irrational case.

For all cases still under consideration set $\xi_*=x'/(\per)$ and choose a sheet near its positive ray. There
\begin{equation}\label{sheet0}
 x''=\per\beta\xi_*+P_*(\xi_*)+H_*(\xi_*^{-1/D}),
 \qquad P_*(\xi_*)=\sum_{j=1}^{D-1}c_j^*\xi_*^{j/D},
\end{equation}
with $H_*$ holomorphic at zero. We use new local notation $P_*$ only in this section, unrelated to the leading polynomial in Section~\ref{sec:moving}. For real irrational $\beta$ the highest index with nonzero coefficient is $d$. The sign of $a$ and the sheet can be chosen with $\Re c_d^*>0$. In fact varying the sign and the sheets rotates this coefficient by all multiples of $\pi d/D$ without changing $x''-\beta x'$. The rotation has order at least three. For nonreal $\beta$ every sheet works since the linear term has positive real part on the ray.

\subsection{Monomial preparation and the edge choice}
Put $\tau=\xi_*^{-1/D}$. Except in the regular rational case $d=0$, the second exponential grows faster than any power along this ray. Introduce
\[
 r=(u'')^{-1}\tau^{-A}
\]
for a sufficiently large positive integer $A$. A product of small punctured discs in $\tau,r$ maps to the open prepared after Lemma~\ref{rationalidentity}. Indeed, after excluding finitely many points on the base curve, the remaining exclusions can be avoided by keeping a finite list of Laurent polynomials in $(u'')^{-1}$ over the meromorphic curve field nonzero. Factor out the least power in each and put $(u'')^{-1}=r\tau^A$. For large $A$ the remaining coefficient of lowest degree in $r$ dominates near the origin after a power of $\tau$ is removed, leaving a holomorphic unit. Include in these choices the denominators of monic equations for $u',y,\psi_j$ and their inverses.

A common power substitution $\tau=\sigma^m$, $r=\rho^m$ splits the finite cover into holomorphic sheets, since the fundamental group of the punctured product is $\Z^2$. For each function $f$ in the list, on each sheet
\begin{equation}\label{mono}
 f=\sigma^{a_f}\rho^{b_f} U_f(\sigma,\rho),\qquad
 a_f,b_f\in\Z,\quad U_f(0,0)\ne0.
\end{equation}
In fact the monic equations bound $f$ and $1/f$ by inverse powers of $|\sigma\rho|$. Multiplication by a sufficiently high power of $\sigma\rho$ gives holomorphic extensions by the Laurent expansion in two variables. The product of the two extensions is a monomial. Factoring out the orders on the axes leaves two functions whose product is a unit, proving \eqref{mono}.

Set $u''=e^{x''}$. On making coherent root choices in \eqref{mono} we obtain
\begin{equation}\label{prepared}
 f=\tau^{\lambda_f^*}\exp(\mu_f x'')
      U_f\big(\tau^{1/m},\tau^{-A/m}\exp(-x''/m)\big),
 \qquad \lambda_f^*,\mu_f\in m^{-1}\Z .
\end{equation}
Explicitly $\mu_f=-b_f/m$ and $\lambda_f^*=(a_f-A b_f)/m$, by substituting $\rho=\tau^{-A/m}\exp(-x''/m)$. Constants of modulus one from the roots are absorbed into the holomorphic units. In the regular rational case $e^{x''}$ is a holomorphic unit in $\tau$. No nonzero algebraic denominator on the base becomes identically zero after this substitution by the transcendence of $e^{x''}$ over the curve field. Meromorphicity at this particular place therefore gives the good open on a sufficiently small punctured disc. The one-variable argument gives \eqref{prepared} with $\mu_f=0$ and the second argument omitted. No exponential small variable will be needed in this case.

In the irrational case we can and do choose a sheet where
\begin{equation}\label{edgechoice}
 \mu_{u'}=0 .
\end{equation}
Fix small nonzero $\tau$ and let $r\to0$. After removing the highest power of $u''$, the Laurent equation tends to the edge polynomial in $u'$, with at least two terms and hence a finite nonzero root. A small circle about such a root, away from zero, gives nearby roots by Rouch\'e. They all have lifts to our finite cover. On every sheet where $b_{u'}\ne0$, \eqref{mono} forces $u'$ to tend to zero or infinity for fixed $\tau$. There are finitely many sheets, so at least one has $b_{u'}=0$, which gives \eqref{edgechoice}. This can be done for each choice of base sheet in \eqref{sheet0}.

\subsection{The inverse period}
In the rational case let $\mu=\mu_{u'}$ and replace $\xi_*$ by
\[
 \xi=(x'-\mu x'')/(\per).
\]
In the irrational case let $\xi=\xi_*$, so the formula holds as well by \eqref{edgechoice}. In the rational case the correction has lower pole order, hence $\tau=\xi^{-1/D}$ times a holomorphic unit of $\xi^{-1/D}$ with leading value one, by local inversion at the pole. Thus in both cases we have
\begin{align}
 x''&=\per\beta\xi+P(\xi)+H(\xi^{-1/D}),\qquad
 P(\xi)=\sum_{j=1}^{D-1} c_j\xi^{j/D},\label{newP}\\
 f&=\xi^{\lambda_f}\exp(\mu_f x'')\,
        \widetilde U_f\big(\xi^{-1/M},\xi^{A/M}\exp(-x''/m)\big),
       \qquad M=mD,\quad \lambda_f\in M^{-1}\Z .\label{newform}
\end{align}
Here $P$ in \eqref{newP} denotes the fractional-power part of the expansion, and $\widetilde U_f$ is a holomorphic unit. The change from \eqref{prepared} multiplies each argument by a unit, absorbed in $\widetilde U_f$, and $\lambda_f=-\lambda_f^*/D$. For rational directions with $d>0$ the top exponent is $d/D$ with $\Re c_d>0$ as before. For irrational directions \eqref{newP} is \eqref{sheet0} unchanged. The second argument in \eqref{newform} is omitted as specified in the regular case.

Put $\lambda=\lambda_{u'}$, $\kappa=\lambda/(\per)$. For a large positive real variable $z$ set
\begin{align}
 w&=z^{-1/M},\qquad b_0=w\log z,\notag\\
 E&=z^{A/M-\beta\lambda/m}
      \exp\big(-(\per\beta z+P(z))/m\big).\label{Esmall}
\end{align}
Whenever used, $E$ is smaller in modulus than every inverse power of $z$. Even when $\beta$ is real irrational, the real part of the leading fractional term is positive, which suffices on the ray.

\begin{lemma}\label{inverse}
With compatible logarithms, $T_0=z$ has a branch for all sufficiently large positive $z$ on which
\begin{align}
 \xi&=z+\kappa\log z+G(w,b_0,E),\label{inversesol}\\
 f(z)&=z^{\gamma_f}\exp\big(\mu_f(\per\beta z+P(z))\big)
       V_f(w,b_0,E),\qquad
       \gamma_f=\lambda_f+\mu_f\beta\lambda .\label{after}
\end{align}
Here $G$ is holomorphic at zero and each $V_f$ is a holomorphic unit. The formulas give analytic germs along the ray. In the rational case they hold on a fixed smaller sector. The derivative of $T_0$ with respect to $\xi$ is $1+o(1)$ at these points.
\end{lemma}

\begin{proof}
Set $\xi=z+\kappa\log z+g$. Then
\[
 \xi/z=1+\kappa w^{M-1}b_0+w^M g .
\]
For $1\le j<D$ the difference
\[
 \xi^{j/D}-z^{j/D}=w^{-mj}\big((\xi/z)^{j/D}-1\big)
\]
is holomorphic in $(w,b_0,g)$ and vanishes at $w=b_0=0$, since $mj\le M-1$. The second argument of \eqref{newform} is therefore $E$ times a holomorphic unit, including the factor $\exp(-\per\beta g/m)$. The first is $w$ times a holomorphic unit. Using the definition of $\xi$ to absorb $\mu_{u'}x''$, the equation for $g$ becomes
\[
 g=\kappa\log(\xi/z)+\frac{1}{\per}
 \log\widetilde U_{u'}\big(\xi^{-1/M},\xi^{A/M}\exp(-x''/m)\big).
\]
The right side is holomorphic in the independent variables $(w,b_0,E,g)$ and independent of $g$ at $w=b_0=E=0$. The implicit function theorem proves \eqref{inversesol}. Substitution in \eqref{newform} gives \eqref{after}, since the linear term in $x''$ contributes the additional power $z^{\mu_f\beta\lambda}$. For $\beta=0$ the decaying exponential remains small in a fixed sector if it occurs. In general we only need holomorphic neighborhoods of the positive arguments. Direct differentiation of $T_0$ in the above coordinates gives $1+o(1)$, since the derivative of the small exponential argument is itself times a bounded quantity by \eqref{newP}. The argument without the second variable is identical with all those terms omitted.
\end{proof}

\section{Avoidance and the geometry of the exceptional edges}\label{sec:finish}

For sufficiently large integral $z=n$ the construction in Lemma~\ref{inverse} yields transverse exponential points. It stays in the chosen finite covers because the ramified parameters stay in the punctured product, or the punctured disc in the regular case. We finish by proving that the finitely many equalities \eqref{inttest} cannot account for every such point in the cases stated.

\subsection{Small and subexponential lifts}
For $\mu_y\le0$, each function $(y-\log\psi_j)/(\per)$ has the form of Lemma~\ref{slowint}. To see this, a logarithm of \eqref{after} for $\psi_j$ is
\[
 \gamma_{\psi_j}\log z+\mu_{\psi_j}(\per\beta z+P(z))
                  +\log V_{\psi_j}(w,b_0,E).
\]
All terms are powers in $M^{-1}\Z$ times analytic germs after absorbing the log using $b_0$. For $\mu_y<0$ extract the nonnegative integral power $E^{-m\mu_y}$ in \eqref{after}. The remaining exponent of $z$ is
\[
 \gamma_y +m\mu_y(A/M-\beta\lambda/m)
     =\lambda_y+A\mu_y/D\in M^{-1}\Z .
\]
This also accounts for the case $\mu_y=0$. A common outside power of $z$ suffices for the sum. By Lemma~\ref{rationalidentity} the resulting function cannot equal a polynomial in $\Q[z]$ on a tail. Such an equality on the continuous real arguments in \eqref{inversesol} would hold on an analytic germ by uniqueness, and $T_0$ is the variable $z$. Lemma~\ref{slowint} now excludes only a set of density zero for each root. This proves the desired avoidance in this case.

For a rational direction with $\mu_y>0$ we are in the case $d>0$. Here $\beta=0$ and $P$ has top exponent $d/D<1$ with leading coefficient of positive real part. Thus on a fixed sector $y$ grows faster than every power and $\log\psi_j$ has at most polynomial growth. By \eqref{after} each test function has the form of Proposition~\ref{fast} with exponential part $\mu_y P$. At most $O_\varepsilon(N^{d/D+\varepsilon})$ indices of $[N,2N]$ fail for any one test. Taking $\varepsilon<1-d/D$ proves case 1 of Theorem~\ref{edge}.

\subsection{A necessary phase condition}
Suppose now the direction is irrational and $\mu_y>0$. If the desired open is missed by all transverse points, at every sufficiently large integer $n$ some equality \eqref{inttest} holds. In particular
\[
 |\Re y(n)|=O(n),
\]
since each chosen logarithm has size $O(n)$. The leading factor in \eqref{after} makes $|y(n)|$ larger than every fixed power of $n$. The unit $V_y$ tends to a nonzero constant. Taking arguments modulo $\pi$ therefore gives, for a real constant $C$,
\begin{equation}\label{phasecondition}
 \dist\big(2\pi\mu_y(\Re\beta)n+\mu_y\Im P(n)
            +(\Im\gamma_y)\log n+C,\ \pi\Z\big)\longrightarrow0 .
\end{equation}
The constant includes the shift by $\pi/2$ for a purely imaginary direction. This test no longer depends on the index $j$ of the failed condition, so that $j$ may change freely with $n$.

All terms except the linear one have consecutive differences tending to zero. Taking differences in \eqref{phasecondition} shows that
\begin{equation}\label{res}
 2\mu_y\Re\beta\in\Z.
\end{equation}
For real irrational $\beta$ this is impossible since $\mu_y$ is positive rational. The case without a second direction was covered by Theorem~\ref{realpole}, proving case 2.

For nonreal $\beta$ subtract the linear term in \eqref{phasecondition}. The nearest multiple of $\pi$ to the remainder is eventually fixed, since the distance tends to zero and consecutive differences tend to zero. Thus the remainder converges. Comparing the distinct positive powers in $P$ and the logarithm gives
\begin{equation}\label{realcoeff}
 \Im c_j=0\ (1\le j<D),\qquad \Im\gamma_y=0,\qquad \lambda=0 .
\end{equation}
The last consequence uses $\gamma_y=\lambda_y+\mu_y\beta\lambda$, $\Im\beta\ne0$ and $\lambda_y,\lambda\in\Q$. Moreover \eqref{res} makes $\Re(L(b)/L(a))$ rational. This is equivalent to the existence of a nonzero integral combination of $L(a),L(b)$ perpendicular to $L(a)$, since the real part of the quotient by $L(a)$ measures projection onto that direction. The basis was chosen from an arbitrary edge. This proves case 3.

\subsection{The second direction}
Let $\alpha$ be nonreal and suppose $d$ exists. Put
$K=\det(v_D,v_d)$, using these two vectors as columns. Then $K\ne0$. On the edge-adapted sheet the coefficient in \eqref{newP} satisfies
\begin{equation}\label{cd}
 c_d=\frac{\det(a,b)K}{L(a)}
                \left(\frac{\per}{L(a)}\right)^{d/D}
\end{equation}
where the rows have the displayed order in their determinant. Indeed $x''-\beta x'$ has no terms of degree greater than $d$ in $t$, since every such vector is proportional to $v_D$. Its coefficient at degree $d$ is
$(L(a)b v_d-L(b)a v_d)/L(a)$, and $t^D\sim\per\xi/L(a)$.

Under failure of density the argument leading to \eqref{realcoeff} applies on every original sheet, since for each of them an inverse sheet with $\mu_{u'}=0$ exists. Passing to the next $D$th root rotates $c_d$ by $e^{2\pi\ii d/D}$. For all values to be real with $0<d<D$ we need $d=D/2$. Squaring \eqref{cd} then forces
\begin{equation}\label{rays}
 \per K^2/L(a)^3\in\R_{>0}.
\end{equation}
For a segment both $(a,b)$ and $(-a,-b)$ are admissible choices, since all support terms have the same second exponent. This changes the sign in \eqref{rays}, a contradiction.

For a polygon with interior the directions $a$ orient its edges consistently. In fact
\[
 \Im\frac{L(b)}{L(a)}=
 \det(a,b)\frac{\Im\big(\overline{(v_D)_1}(v_D)_2\big)}{|L(a)|^2},
\]
so $\det(a,b)$ has constant sign by the choice $\Im\beta<0$. For $m_0$ on the edge all other points $m$ satisfy
$\det(a,m-m_0)/\det(a,b)\le0$ by the highest-power convention. Thus the polygon stays on the same side of each directed edge. The invertible real map $L$ preserves this consistency, possibly reversing orientation. By \eqref{rays} the image edge directions lie on three rays $120$ degrees apart. A convex polygon has at most one full edge on each directed ray. Closing a nondegenerate polygon requires all three, with equal lengths by the unique relation among the three unit vectors. This proves case 4.

For the final assertion of Theorem~\ref{edge}, consider the map on real projective directions in the row space which, after applying $L$, takes a direction to its perpendicular. This is a projective involution without real fixed points. If three distinct rational directions have rational images, the map is defined over $\Q$, since it is determined by the images of a projective frame. In column notation a representing matrix is a quarter turn applied to the Gram matrix
\[
 \begin{pmatrix}1&\Re\alpha\\ \Re\alpha&|\alpha|^2\end{pmatrix}
\]
obtained by dividing the metric by $|(v_D)_1|^2$. Hence the Gram matrix is rational up to scale, and the entry one makes it rational. The nonreal root $\alpha$ of $T^2-2(\Re\alpha)T+|\alpha|^2$ is imaginary quadratic. Two distinct rational directions with rational images already supply a third by involutivity unless they are perpendicular to one another. If $\alpha$ is not imaginary quadratic, case 3 therefore permits at most a single perpendicular pair of directions under failure of density. A convex polygon with interior using only those directions is a rectangle. An equilateral triangle has three distinct projective directions. This finishes Theorem~\ref{edge}.

\subsection{Orders of the edge coefficients}
There is a further test when none of the directions above rules out a persistent phase. It uses the coefficients as functions on $X$ and so can distinguish two equations with identical Newton polygon.

\begin{cor}\label{orders}
Suppose the leading ratio is nonreal at a pole as in Theorem~\ref{edge}. Write $P(u)=\sum p_m u^m$ for the generic Laurent equation of $B$. If transverse exponential points fail to be dense on the cylinder, the orders of $p_m$ at this place are equal at all vertices of $\Delta$. On each edge, every nonzero coefficient on that edge has order at least the common vertex order. This includes a segment with its two endpoints.
\end{cor}
\begin{proof}
Use an edge-adapted pair $a,b$ and the punctured product in Section~\ref{sec:branches}. In the edge polynomial as a polynomial in $u'$ remove the lowest power, leaving nonzero constant and leading coefficients. For fixed small $\tau\ne0$ every root is the limit of roots of the full equation as $r\to0$, by a small contour around the root. Passing through the finite cover and to a subsequence among the finitely many sheets, every such root comes from a sheet with $b_{u'}=0$ in \eqref{mono}. This argument applies to each root separately, including a multiple root.

On every one of the sheets with $b_{u'}=0$ we can carry out the inverse-period construction. If the cylinder fails density choose a nonempty principal open missed by all transverse points. The small-lift argument precludes $\mu_y\le0$ on any of these sheets, and \eqref{realcoeff} then forces $\lambda=0$ on each. Hence also $a_{u'}=0$ in \eqref{mono}. All the limiting edge roots and their inverses are uniformly bounded as $\tau\to0$ by the finitely many unit bounds. By the elementary symmetric formulas, after division by the leading coefficient all coefficients are bounded and the constant term is bounded away from zero. Taking orders on the curve gives equality at the endpoints and the required inequality between them. Propagate the equality along the edges.
\end{proof}

\begin{example}
Let $X$ be the line $x=(t,\ii t)$ and use
\[
 P=1+t u_1+u_2+u_1u_2 .
\]
The image polygon is a square and there is no second direction. Nevertheless Corollary~\ref{orders} gives density for every additively free algebraic lift. Indeed $P$ is irreducible over $\C(t)$, since the two coefficients $1+t u_1$ and $1+u_1$ in the linear equation for $u_2$ are coprime. The generic rational parametrization $u_2=-(1+t u_1)/(1+u_1)$ has a zero and a pole away from $0,\infty$ in $u_1$. This proves multiplicative freedom, while $t,\ii t$ are additively free. The vertex orders at infinity differ.
\end{example}

\begin{example}
For an unequal-order example take $x=(t^3,t^2)$, $u_1+u_2=1$ and $y=u_2+u_2^{-1}$. The torus equation is multiplicatively free, and $y$ varies on every generic torus fibre, so $(x,y)$ is additively free. The direction at infinity is rational and the equation depends on the first torus coordinate. Theorem~\ref{edge} gives density even though the growth of the lifted coordinate on the large-$u_2$ branch is exponential in a fractional power of the period. On this branch the bound of Proposition~\ref{fast} has exponent $2/3+\varepsilon$.
\end{example}

\section{Scope of the conclusions}

The dimension bound in Theorem~\ref{main} comes from the sum of two deficits. When the additive hypersurface moves under the generic fibre directions, following a curve in that fibre leaves one scalar equation. For an invariant cylinder we instead use a lower-dimensional projection. With two independent additive equations the same elimination would in general leave two simultaneous conditions. The connected graph used for Proposition~\ref{match} controls a single real linear functional, and the argument gives no corresponding simultaneous matching theorem.

For density through codimension three the unresolved configuration is more specific. It suffices by Proposition~\ref{scalar} to treat a function $y$ algebraic over a surface above a plane curve and to avoid finitely many algebraic values of $e^y$ at the isolated base solutions. At a nonreal pole the edge and order tests are necessary conditions for failure. They do not give a converse. Even when those tests permit a persistent phase, \eqref{phasecondition} is much weaker than the original integral logarithm equation. At rational leading directions the test can also be inconclusive if the generic Laurent equation depends only on the slower character. The existence and infinitude conclusions require no exclusion of these configurations.

\end{document}